\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage{newtxtext,newtxmath}
\usepackage[width=6.24in,height=9.07in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{enumitem,fancyhdr}
\usepackage[hypertexnames=false,hidelinks,pdftitle={The average number of 3-torsion elements in the class groups of cubic fields},pdfauthor={Manjul Bhargava}]{hyperref}
\usepackage{xurl}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}

\theoremstyle{definition}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}\newcommand{\LL}{\mathcal L}
\newcommand{\V}{\mathcal V}
\newcommand{\A}{\mathcal A}\newcommand{\U}{\mathcal U}
\newcommand{\Cl}{\mathrm{Cl}}\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Nm}{\operatorname{N}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SL}{\mathrm{SL}}\newcommand{\GL}{\mathrm{GL}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\eps}{\varepsilon}\newcommand{\vol}{\operatorname{vol}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\newcommand{\ga}{\mathfrak a}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PGL}{\mathrm{PGL}}\newcommand{\PP}{\mathbb P}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\sll}{\mathfrak{sl}}
\newcommand{\Dfr}{\mathfrak D}\newcommand{\diag}{\operatorname{diag}}

\newcommand{\av}{\operatorname{Avg}}\newcommand{\E}{\mathbf E}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ncal}{\mathcal N}

\allowdisplaybreaks[1]
\newcommand{\Adel}{\mathbb A}

\title{The average number of $3$-torsion elements\\in the class groups of cubic fields}
\author{Manjul Bhargava}
\date{December 17, 2026}
\begin{document}
\maketitle
\vspace{-.225in}
\begin{abstract}
We determine the average size of the $3$-torsion subgroups of the
class groups of cubic fields ordered by absolute discriminant.
For totally real and complex cubic fields, we obtain averages of
approximately $1.27094$ and $1.65575$, respectively. If we restrict
to cubic fields of fundamental discriminant, then the corresponding
averages are $10/9$ and $4/3$. We also prove that, for either signature, the average number of
cube roots of the ideal class of the different is $1$. All these results
admit refinements in which we specify the completions of the
cubic field at its totally ramified primes.
\end{abstract}

\section{Introduction}

The purpose of this paper is to prove the following theorem.

\begin{thm}\label{t:main}
Let $\Cl(C)$ denote the ideal class group of a number field $C$.
When cubic fields $C$ are counted up to isomorphism and ordered by
absolute discriminant, the average value of $h_3(C)=|\Cl(C)[3]|$ is
\[
 \begin{array}{ll}
  G+T/9\approx1.27094 & \text{for totally real cubic fields},\\[3pt]
  G+T/3\approx1.65575 & \text{for complex cubic fields},
 \end{array}
\]
where
\[
 G=\frac{119}{117}\prod_{p\equiv1\bmod3}
                    \left(1+\frac{2}{p^2+p+1}\right),\qquad
 T=\prod_p\left(1+\frac{2}{p^2+p+1}\right).
\]
\end{thm}

The constants $G$ and $T$ arise from the genus number and total
ramification, respectively. For a cubic field $C$, let $t(C)$ be
the number of primes totally ramified in $C$, and let $s(C)$ be
the number of these primes $p$ for which $C\otimes\Q_p$ is cyclic
over $\Q_p$. Then $G$ and $T$ are the average values of $3^{s(C)}$
and $3^{t(C)}$, respectively. Indeed, for a non-Galois cubic field
$C$, the genus number of $C$ is $3^{s(C)}$ by a theorem of Fr\"ohlich
(see \cite[Theorem~5]{MT}), and its average was determined by
McGown and Tucker \cite[Theorem~2]{MT}.

We prove the following refinement of Theorem~\ref{t:main}.

\begin{thm}\label{t:local}
Let $S$ be a finite set of $t$ primes, and for each $p\in S$ let
$C_p$ be a totally ramified cubic extension of $\Q_p$. Suppose
that exactly $s$ of these extensions are cyclic. Then, as $C$
ranges over the cubic fields of a given signature in which precisely
the primes in $S$ are totally ramified and for which
$C\otimes\Q_p\simeq C_p$ for all $p\in S$, we have
\begin{equation}\label{eq:localmean}
   \av_C h_3(C)=3^s+\frac{3^t}{3\nu},\qquad
   \nu=\begin{cases}3&\text{in the totally real case},\\
                    1&\text{in the complex case}.\end{cases}
\end{equation}
The same averages are obtained if we further prescribe the completions
of $C$ at finitely many primes outside $S$, provided the resulting
family has positive density.
\end{thm}

Taking $S=\varnothing$, we see that the average size of $\Cl(C)[3]$
for cubic fields $C$ of fundamental discriminant is $10/9$ in the
totally real case and $4/3$ in the complex case. If the only totally
ramified prime is $2$, then the corresponding averages are $4/3$
and $2$, while if it is $7$, they are $10/3$ and $4$. Indeed, for
$p\ne3$, a totally ramified cubic extension of $\Q_p$ is cyclic if
and only if $p\equiv1\bmod3$.

Theorems~\ref{t:main} and~\ref{t:local} give the average number of
cube roots of the \emph{identity} in the class group of a cubic field.
What if we replace the identity by the class of the \emph{different}?

\begin{thm}\label{r:different}
When cubic fields are ordered by absolute discriminant, the average
number of cube roots of the class of the different is one. The
same holds for totally real and complex cubic fields separately,
and for each of the families of Theorem~$\ref{t:local}$.
\end{thm}

Thus, for example, among complex cubic fields in which $7$ is the
only totally ramified prime, the identity has on average four cube
roots, whereas the class of the different has on average one.
The latter is precisely the average one would obtain by choosing
an ideal class at random in each field. Indeed, in any finite group
$A$, the sum over $a\in A$ of the number of cube roots of $a$ is $|A|$.
 
We are not aware of any prior heuristics, including the beautiful and extensive class group heuristics of 
Cohen and Martinet~\cite{CM} (where the prime 3 was excluded for non-Galois cubic fields due to being a bad prime) that previously predicted the constants occurring in 
Theorems \ref{t:main}--\ref{r:different}.

\subsection{The relation with the second moment for quadratic fields}

The problem is closely related to the second moment of the 3-torsion of the class
groups of quadratic fields~\cite{B}.  To see why, it is instructive to explain how the case of fundamental discriminants, with
no further local conditions, follows immediately from the first two moments of
$3$-torsion in quadratic class groups, as obtained in \cite{DH} and \cite{B}, respectively. 

Let $d$ be the discriminant
of a quadratic field $K$, and write $h_3(d)=h_3(K)$. By class field
theory, the number of cubic fields $C$ of discriminant $d$ is
$(h_3(d)-1)/2$. Moreover, for each such $C$, we have
$h_3(C)=h_3(d)/3$ by a theorem of Gerth \cite{G}
(see also \cite[Appendix~A]{B}).

Thus each $d$ occurs with multiplicity $(h_3(d)-1)/2$ in our average
over cubic fields. It follows that the desired average is
\[
   \frac{\E[h_3(d)^2]-\E[h_3(d)]}{3(\E[h_3(d)]-1)}
   =\frac{1+4/\nu+1/\nu^2-(1+1/\nu)}{3/\nu}
   =1+\frac1{3\nu},
\]
where the expectations are taken over quadratic field discriminants
of the given sign. Here we have used the theorem of Davenport and
Heilbronn \cite{DH} for the first moment and
\cite[Theorems~1 and~2]{B} for the second.

\subsection{Cubic fields with prescribed ramification}

We now describe how the preceding argument changes when $C$ has totally
ramified primes. Let $C$ be a non-Galois cubic field with normal
closure $N$ and quadratic resolvent $K=\Q(\sqrt d)$, where
$d=\disc K$. Write $\Delta=\disc C=df^2$. The primes dividing $f$
are precisely the primes totally ramified in $C$.

To $C$ we associate the group $\Bcal(C)$ of classes in
$K^\times/K^{\times3}$ whose norms are cubes in $\Q^\times$,
whose valuations away from $f$ are multiples of three, and which
are locally norms from the cyclic cubic extension $N/K$ at all
primes dividing $f$. We prove that, for $d\ne-3$,
\begin{equation}\label{eq:key}
                   3\nu h_3(C)=3^{t(C)}|\Bcal(C)|.
\end{equation}
When $f=1$, we have $|\Bcal(C)|=\nu h_3(d)$, and so we recover
Gerth's formula. In general, the local norm conditions depend on
the cubic field $C$ even when its quadratic resolvent is given.
Thus we must count the cubic field and the quadratic class together.

For the families of Theorem~\ref{t:local}, omitting the finitely
many cyclic fields and fields with $d=-3$, we show that
\begin{equation}\label{eq:desired}
                  \av_C (|\Bcal(C)|-1)=3\nu\,3^{s-t}.
\end{equation}
Each of the $t$ totally ramified primes imposes a norm condition
of index three. Exactly $s$ of these primes split in $K$, and at each of
them we also have three choices for the valuations modulo three.

To prove \eqref{eq:desired}, we represent $C$ by a binary cubic
form $F$ of discriminant $\Delta$. As in \cite{B}, a primitive
vector in a lattice attached to a class in $\Bcal(C)$ yields a
representative $\beta=(y+c\sqrt\Delta)/2$ of the class, with
$\Nm\beta=x^3$. How do we impose the condition that $\beta$ be a local
norm? By Lemma~\ref{l:norm}, for $cx\ne0$, $\beta$ is a local norm
if and only if there exist two traceless $3\times3$ matrices $X,Y$
over the local field spanning a totally isotropic plane for the
quadratic form $Z\mapsto-\Tr(Z^2)/2$ and satisfying
\[
 F(u,v)=c\det(uX+vY),\qquad x=-c^2\Tr(X^2Y^2),\qquad
 y=-c^3\det[X,Y].
\]
Thus the norm condition arises naturally in the parametrization
of \cite{B}. We extend the count of pairs of matrices in \cite{B}
to allow local conditions on both the field and the class, thereby
obtaining \eqref{eq:desired}. Substituting \eqref{eq:desired} in
\eqref{eq:key} gives \eqref{eq:localmean}.

\subsection{Cube roots of the class of the different}

Let $\Dfr_C$ denote the different of $C$. By orthogonality of
characters, the number $q(C)$ of cube roots of its class is
\[
 q(C)=\#\{[\ga]\in\Cl(C):[\ga]^3=[\Dfr_C]\}
     =\sum_{\substack{\chi\in\Cl(C)^\vee\\\chi^3=1}}
                                          \chi(\Dfr_C^{-1}).
\]
The trivial character contributes one. For a nontrivial character
obtained by composing a cubic Dirichlet character with the norm,
we obtain cancellation by sorting the discriminants into residue
classes. To deal with the remaining characters, we again count pairs.

A non-Galois cubic field of discriminant $df^2$ determines, up to sign, a class $b$ in $H^1(\Q,\F_3(\chi_d))$, where $\chi_d$ is the
quadratic character of discriminant $d$. Each of the remaining
characters determines a second class $a$ in the same group,
independent of $b$ and well defined modulo the line spanned by $b$.
The counting theorem used to prove Theorem~\ref{t:local}, together
with global duality, gives the average number of such pairs.

To evaluate the character, we represent the pair by a pencil of
self-adjoint matrices over the Eisenstein field. The three possible
values of the character may then be distinguished by the determinant
of a change of basis. We apply the equidistribution theorem of
Einsiedler, Margulis and Venkatesh \cite{EMV} to closed orbits of a
unitary group to obtain the desired cancellation. Since we already
know the asymptotic number of pairs, it suffices to obtain lower
bounds for two counts with nonnegative weights.

We prove the result more generally for Gorenstein cubic orders of
any fixed index. When congruence conditions are imposed on the
discriminant, the nontrivial norm characters need no longer give
zero on average. In Theorem~\ref{r:cancel} we give a product formula
for the contribution of all the norm characters. It is this form of
the result that is useful in counting ternary cubic forms of
vanishing Aronhold invariant.

\subsection{Organization of the paper}

In Section~\ref{s:algebra} we prove \eqref{eq:key}. In
Section~\ref{s:transfer} we state an averaging theorem with local
conditions on both the cubic field and the quadratic class.
We count the classes with a choice of primitive vector in
Section~\ref{s:analytic} and remove this choice in
Section~\ref{s:unmark}. In Section~\ref{s:end} we deduce
Theorems~\ref{t:main} and~\ref{t:local}.

In Section~\ref{r:classes} we state the result for cubic orders,
associate a pair of classes to a character, and count these pairs.
In Section~\ref{s:forms} we express the value of the character in
terms of a pencil of matrices. We determine the integral orbits in
Section~\ref{s:graph} and compute the local integrals in
Section~\ref{s:measure}. We apply equidistribution in
Section~\ref{s:emv}, carry out the sieve in Section~\ref{s:sieve},
and remove the choice of primitive vector in
Section~\ref{r:conclude}. Finally, in Section~\ref{r:finish} we
deduce Theorem~\ref{r:different}.

\section{A descent from the cubic field}\label{s:algebra}

Let $C$ be a non-Galois cubic field of discriminant $\Delta=df^2$,
with quadratic resolvent $K$ and normal closure $N$. We first
show that the set $S=S(C)$ of totally ramified primes in $C$
is precisely the set of primes dividing $f$. Let $\mathfrak f$
denote the conductor of the cyclic extension $N/K$ (cf.~\cite{CT}).
Decomposing the regular representation of $S_3$ and applying the
conductor--discriminant formula over $\Q$ and over $K$ gives
\[
 |\disc N|=|d|\,|\Delta|^2=|d|^3(\Nm\mathfrak f)^2 .
\]
Thus $\Nm\mathfrak f=f^2$. Conjugation interchanges the two
nontrivial characters of $\operatorname{Gal}(N/K)$, so fixes
$\mathfrak f$. Hence $\mathfrak f=f\OO_K$, since at split primes
the two exponents agree and at ramified primes the exponent is
even. Now inertia in $N/K$ is nontrivial precisely when inertia
in $N/\Q$ contains a three-cycle, i.e., precisely at the primes
totally ramified in $C$.

Until Section~\ref{s:end} we exclude the case $d=-3$, so that
$\mu_3(N)=1$.

For a quadratic field or quadratic \'etale algebra $K$ over $k$, put
\[
   \A(K)=\ker\big(K^\times/K^{\times3}
                   \xrightarrow{\Nm} k^\times/k^{\times3}\big).
\]
For $K_p=K\otimes\Q_p$, write $\A_p=\A(K_p)$ and let $\U_p$ be its
subgroup of classes represented by units. Let $\Ncal_p(C)\subset\A_p$
be the subgroup represented by norms from $N\otimes\Q_p$ over $K_p$.
Define
\[
 \Bcal(C)=\{\alpha\in\A(K):\ \alpha_p\in\U_p\ (p\notin S),\
                      \alpha_p\in\Ncal_p(C)\ (p\in S)\}.
\]
As usual, an element and its cube class may be denoted by the same
letter. Since units are norms at every prime outside $S$ and
there is no condition at infinity, the Hasse norm theorem implies
that every representative of a class in $\Bcal(C)$ is a norm
from $N/K$.

\begin{prop}\label{p:key}
Let $\V(C)$ be the group of classes in $C^\times/C^{\times3}$
whose valuations are divisible by three. There is an exact sequence
\[
  1\longrightarrow\langle p:p\in S\rangle
   \longrightarrow\V(C)\longrightarrow\Bcal(C)\longrightarrow1,
\]
where the first group is generated by the classes of the rational
primes in $S$ and has order $3^t$.
\end{prop}
\begin{proof}
Choose $\sigma,\tau\in\Gal(N/\Q)$ of orders three and two with
$C=N^{\langle\tau\rangle}$. We first construct the map on all
classes in $C^\times/C^{\times3}$ of cube norm. For such a
class represented by $\gamma$, write
\[
       \Nm_{C/\Q}\gamma=x^3,\qquad
       w=\frac{\sigma\gamma}{\sigma^2\gamma},\qquad
       \frac{\sigma w}{w}=\left(\frac{\sigma^2\gamma}{x}\right)^3.
\]
The element $\sigma^2\gamma/x$ has norm one over $K$. By Hilbert 90
choose $z\in N^\times$ with $\sigma z/z=\sigma^2\gamma/x$.
Then $\alpha=w/z^3$ lies in $K$, and its cube class is independent
of the choice of $z$ and of the representative $\gamma$. Indeed
$K^\times/K^{\times3}\to N^\times/N^{\times3}$ is injective, since
a cube root in $N$ of an element of $K$ is unique and therefore
fixed by $\sigma$. The same argument applies to any of the
subfields of $N$.

Since $\tau w=w^{-1}$, the norm of $\alpha$ is a rational cube.
Also $\Nm_{N/K}w=1$, so
$\alpha=\Nm_{N/K}(z)^{-1}$ by $\mu_3(N)=1$. We have thus defined
a homomorphism into the cube-norm classes that are norms from $N$.
The rational classes lie in the kernel. Conversely, if $w$ is a cube,
then the class of $\gamma$ in $N^\times/N^{\times3}$ is Galois
invariant. For each automorphism $g$ the unique cube root of
$g\gamma/\gamma$ gives a cocycle. Hilbert 90 makes it a coboundary,
so $\gamma$ differs from a rational number by a cube.

To prove surjectivity, let $\alpha=\Nm_{N/K}u_0$ with
$\Nm_{K/\Q}\alpha=x^3$. The element
\begin{equation}\label{eq:unitary}
                 u=\frac{\alpha}{x}\frac{\tau u_0}{u_0}
\end{equation}
satisfies $\Nm_{N/K}u=\alpha$ and $u\tau u=x$.
Now $w=\alpha/u^3$ has norm one over $K$ and $\tau w=w^{-1}$.
Hilbert 90 gives $w=\sigma\gamma/\sigma^2\gamma$ for some
$\gamma\in N^\times$. The identity for $\tau w$ implies
$\tau\gamma/\gamma\in K^\times$. A second application of Hilbert 90,
over $K/\Q$, allows us to multiply $\gamma$ by an element of $K^\times$
so that $\gamma\in C$. Comparing $\sigma w/w=(u/\sigma u)^3$ with
$(\sigma^2\gamma)^3/\Nm_{C/\Q}\gamma$ shows that $\gamma$ has cube
norm. Its class maps to $\alpha$.

It remains to impose the valuation conditions. At $p\notin S$
the ramification indices in $N/\Q$ are one or two. Thus classes
in $\V(C)$ map to $\U_p$. Conversely, if $\alpha_p\in\U_p$,
the valuations of all three conjugates of $\gamma$ at any prime
of $N$ above $p$ agree modulo three, by the formula for $w$ and
its conjugates. Multiplication by a power of $p$ makes them all
multiples of three. At $p\in S$ the unique prime in $C$ has
residue degree one, so its valuation is already a multiple of
three by the norm condition. Thus, after multiplying $\gamma$ by
suitable powers of finitely many rational primes, we obtain a
preimage in $\V(C)$. The rational classes in $\V(C)$ are precisely
those generated by the primes in $S$, which are independent by
the injectivity proved above for $\Q$.
\end{proof}

Sending the class of $\gamma$ to the ideal class of the cube root
of $(\gamma)$ gives
$\V(C)/(\OO_C^\times/\OO_C^{\times3})\simeq\Cl(C)[3]$.
Since $|\OO_C^\times/\OO_C^{\times3}|=3\nu$ by the unit theorem,
Proposition~\ref{p:key} gives \eqref{eq:key}. In the unramified case the same exact
sequence over $K$ gives $|\Bcal(C)|=\nu h_3(d)$, recovering
$h_3(C)=h_3(d)/3$.

\begin{lemma}\label{l:index}
For $p\in S$ we have
\[
           \frac{|\Ncal_p(C)|}{|\U_p|}
             =\begin{cases}
                 1&\text{if $C\otimes\Q_p$ is cyclic},\\
                 1/3&\text{otherwise}.
               \end{cases}
\]
\end{lemma}
\begin{proof}
The quotient $\A_p/\U_p$ has order three in the split quadratic
algebra and order one in a quadratic field. This follows by taking
valuations in the norm equation. The split case occurs exactly
when the totally ramified cubic is cyclic. In that case the two
components of a class in $\A_p$ are inverse cube classes, and
the norm condition in either component has index three by local
class field theory. In the field case the local Galois group is
$S_3$. Conjugation therefore acts by inversion on the cyclic
quotient of order three given by local reciprocity. The image of
the minus eigenspace $\A_p$ is the entire quotient. This argument
applies also at $3$.
\end{proof}

\section{Local conditions on the cubic field and the quadratic class}\label{s:transfer}

To prove Theorem~\ref{t:local} we need the average of $|\Bcal(C)|-1$.
For Theorem~\ref{r:cancel} we shall need to vary the local conditions
on the quadratic classes. Fix the signature and conductor $f$,
and let $T$ be a finite set of primes containing
all primes dividing $f$.
At each $p\in T$ prescribe the local cubic algebra and, if desired,
congruences on $\Delta$. Outside $T$ require only that the cubic
discriminant be locally fundamental, i.e., that its valuation be the
discriminant exponent of its quadratic algebra. We assume the family
has positive density. As before, we omit cyclic fields and those
with quadratic resolvent $\Q(\sqrt{-3})$.

At each $p\in T$ choose a subgroup
$L_p\subset\Ncal_p(C)$. We allow this prescription to depend
locally constantly on the discriminant. We identify the local
quadratic algebra by its square class. Its two identifications
differ by inversion on $\A_p$, which preserves every subgroup.
At $p\in T$ not dividing $f$, we need not have $L_p\subseteq\U_p$.
Outside $T$ put $L_p=\U_p$. Write
\[
             \Bcal_L(C)=\{\alpha\in\A(K):\alpha_p\in L_p
                                           \text{ for all }p\}.
\]
After subdividing the family we may assume that the local group
orders are fixed.

\begin{thm}\label{t:transfer}
In the family just described,
\begin{equation}\label{e:transfer}
       \av_C\big(|\Bcal_L(C)|-1\big)
                   =3\nu\prod_{p\in T}\frac{|L_p|}{|\U_p|}.
\end{equation}
\end{thm}

We subtract one since the identity class satisfies every local
condition, regardless of the orders of the subgroups $L_p$.

\subsection{A vector in a quadratic lattice}

To count the classes in $\Bcal_L(C)$, we shall associate to each
such class a lattice and count primitive vectors in this lattice.
Choose a representative $\alpha$ of the class and write
\begin{equation}\label{e:factor}
      (\alpha)=\ga J^3,\qquad
         0\le v_{\mathfrak p}(\ga)<3,\qquad \Nm\ga=a^3 .
\end{equation}
Here $J$ is a fractional ideal of $K$. The ideal $\ga$ is supported
over $T$. Its only possible nonzero exponents are $1,2$ in either
order at a split prime, so $a$ divides $\prod_{p\in T}p$.
We mark the class by a primitive vector $z\in J^{-1}$ and put
\begin{equation}\label{e:quadraticmark}
 w=f\alpha^{1/3}z,\quad \beta=w^3,\quad x=w\bar w,\quad
 y=\Tr\beta,\quad c=\frac{\beta-\bar\beta}{\sqrt\Delta},
                 \qquad \sqrt\Delta=f\sqrt d .
\end{equation}
At real embeddings we take the real cube roots. In the complex
case a change of root rotates the lattice and does not affect
$x,y,c$. The quantities $x,y,c$ are integers. Indeed
$\beta/f^3\in\OO_K$, $(x/f^2)^3=\Nm(\beta/f^3)$ is the cube of an
integer, and $(\gamma-\bar\gamma)/\sqrt d\in\Z$ for $\gamma\in\OO_K$.
We have
\[
            \beta=(y+c\sqrt\Delta)/2,\qquad y^2=4x^3+\Delta c^2 .
\]
The lattice $M=f\alpha^{1/3}J^{-1}$ has covolume
\begin{equation}\label{eq:covol}
           \kappa_\pm f a\sqrt{|\Delta|},\qquad
                   \kappa_+=1,\quad\kappa_-=\tfrac12 ,
\end{equation}
using ordinary area in $\R^2$ or $\C$, respectively. Indeed the
covolume of $J^{-1}$ is $\kappa_\pm\sqrt{|d|}/\Nm J$ and the
multiplier has absolute norm $f^2a\Nm J$. The factor $f$ in
\eqref{e:quadraticmark} is included to make $c$ integral even at the conductor.

\subsection{The rational orbit at a prescribed prime}\label{s:rational}

We now recall how the invariants of a marked class arise from a
pair of traceless matrices \cite[\S\S3--5]{B}.
Let $V=\sll_3$, $q(X)=-\Tr(X^2)/2$, and let $H=\PGL_3$ act by
conjugation. For an independent orthogonal isotropic pair $X,Y$
and $c\ne0$, its invariants are
\begin{equation}\label{eq:inv}
 F(s,t)=c\det(sX+tY),\qquad x=-c^2\Tr(X^2Y^2),\qquad
 y=-c^3\det[X,Y].
\end{equation}
They satisfy $y^2=4x^3+c^2\disc F$. Over $\disc F\ne0$ the
fibres are $H$-torsors \cite[Lemma~9]{B}. We use ordinary
$\SL_2$ substitution on the two variables. A change of determinant
$m$ multiplies $x,y,\disc F$ by $m^2,m^3,m^6$, respectively.

\begin{lemma}\label{l:norm}
Suppose $F$ is a binary cubic form over a field $k$ of characteristic
zero, with $\disc F=\Delta\ne0$. Let $c,x,y\in k$ satisfy
$cx\ne0$ and $y^2=4x^3+c^2\Delta$.
Let $C_k$ be its cubic algebra, $K_k$ its quadratic resolvent,
and $N_k$ the algebra of orderings of its three roots. The fibre of
\eqref{eq:inv} has a $k$-point if and only if
$\beta=(y+c\sqrt\Delta)/2$ is a norm from $N_k/K_k$.
\end{lemma}
\begin{proof}
The orderings form a six-element Galois set. Permuting the labels
gives an action of $S_3$ on its algebra, and the invariants under a
three-cycle are $K_k$. Write $\tau$ for the transposition interchanging
the first two labels.

Use the two trace-zero multipliers $M_1,M_2$ of
\cite[\S4.3]{B}. More explicitly, on the cubic algebra take a basis
of the trace-zero plane of the trace dual, as in the binary cubic
correspondence. In source and trace-dual target bases the determinant
of $sM_1+tM_2$ is $F$. In embedding coordinates the two multipliers
are diagonal, have trace zero, and their columns of diagonal entries
have cross product $(1,1,1)^t/\sqrt\Delta$ after ordering. These
identities do not require the discriminant to be fundamental. Indeed,
after making $F(1,0)\ne0$, write
$F(s,t)=a_0s^3+b_0s^2t+c_0st^2+d_0t^3$ and let $z$ have polynomial
$a_0z^3-b_0z^2+c_0z-d_0$. The multipliers are
$-1/(3a_0z^2-2b_0z+c_0)$ and $z$ times this element, in the
standard cubic-ring bases of \cite[\S4.3]{B}.

To give the pair is to give a map $P$ from source to target with
$\det P=c$ and $X=M_1P^{-1}$, $Y=M_2P^{-1}$, up to changes of
bases. To see this over $k$, assume $F(1,0)\ne0$. Then
$YX^{-1}$ and $M_2M_1^{-1}$ have the same separable characteristic
polynomial, as is seen by dividing $F(s,t)$ by $F(1,0)$. They
are therefore conjugate over $k$. Conjugate the pair so that
$YX^{-1}=M_2M_1^{-1}$, and put $P=X^{-1}M_1$. This gives both
equalities and $\det P=F(1,0)/\det X=c$.
Write $P_{\rm emb}=(P_{ij})$ for the matrix in embedding coordinates.
If $B$ is the embedding matrix of the source basis, the trace-dual
basis has embedding matrix $B^{-t}$. Hence
$P=B^tP_{\rm emb}B$ and $\det P=\Delta\det P_{\rm emb}$.
The trace and isotropy equations give $P_{ii}=0$ and show that
the three opposite products $P_{ij}P_{ji}$ agree.
Multiply the entries $P_{12},P_{23},P_{31}$ by $\sqrt\Delta$ and
the reverse entries by $-\sqrt\Delta$. The invariant calculation
of \cite[\S4.3]{B} gives
\[
       \text{forward product}=\beta,\qquad
       \text{reverse product}=\bar\beta,\qquad
       \text{each opposite product}=x .
\]
Thus the six scaled entries are the values of an element $u\in N_k$
on the six orderings, with
$\Nm_{N_k/K_k}u=\beta$ and $u\tau u=x$.
Conversely, such a $u$ determines $P$ by reversing the construction, and
$\det P=\Delta\det P_{\rm emb}=(\beta-\bar\beta)/\sqrt\Delta=c$.
Given any $u_0$ of norm $\beta$, we obtain such a $u$ from
\eqref{eq:unitary} with $\alpha=\beta$. The same argument applies
to products of fields.
\end{proof}

\subsection{Choosing local marks}

At $p\in T$ we shall use only the marks for which $z$ generates
$J_p^{-1}$ and $v_p(c)\le b_p$, with $b_p$ a sufficiently large
fixed integer. Let $\delta_p(\alpha_p)$ be the proportion of
primitive vectors in $J_p^{-1}$ satisfying these conditions, for
additive Haar measure. This notation suppresses the fixed local
data. The proportion depends only on the local class, since
multiplying the representative of $\alpha$ by a cube changes the
coordinate $z$ by the inverse multiplier. It is positive for all
classes if $b_p$ is sufficiently large. Indeed the generator
condition is open and the cubic giving $c$ does not vanish identically
on any open set. There are only finitely many choices to consider,
since changes of the square root defining the quadratic algebra
by a unit do not affect the valuation test.

To express these conditions in terms of the invariants, put
$b=\beta/f^3$. The generator condition says exactly
$0\le v_{\mathfrak p}(b)\le2$ at every prime above $p$. The local
class is $[b]$, and $a_p=p^{v_p(a)}$ is determined by the norm of
the local ideal of $b$. Thus for each $p\in T$ the weight
\begin{equation}\label{eq:weight}
 \psi_p(F,c,x,y)=
    \frac{p^{v_p(f)}a_p}{\delta_p([b])}
\end{equation}
on the indicated set, and zero elsewhere, is locally constant.
We require the prescribed local conditions on $F$ and $[b]\in L_p$.
Here and below the form $F$ is maximal at $p\in T$, i.e., its
associated order is maximal. Both $c$ and $x$ are bounded away
from zero on this compact set. The support consists of soluble
fibres by Lemma~\ref{l:norm}.

The point of \eqref{eq:weight} is that the product of its numerators
is $fa$, precisely the extra factor in \eqref{eq:covol}. Its local
denominators compensate for the restriction on the marks. We shall
see that the same two factors cancel in the finite integrals.

\section{Counting the marked classes}\label{s:analytic}

\subsection{The marked count with local conditions}

In \cite[Theorem~6]{B} we imposed congruence conditions on $c$ and
$F$. We now allow conditions on the lattice and the pair of matrices,
as well as denominators at finitely many primes. For this we use
the sums over planes and the absolute estimates in the cusps
of \cite[\S\S6--11]{B}.
We shall also use the second moment bound
$\sum_{|d|\le X}h_3(d)^2\ll X$ of \cite[Theorem~4]{B}, the
bound for small $c$ of \cite[Theorem~22]{B}, and the estimates
at large primes in \cite[\S15]{B}.

Let $L=\sll_3(\Z)$, and use the family $\LL(c)$ of lattices
\[
   n_b(k/c)L,\qquad
   n_b(t)Z=Z+t\big((Z^tb)\times b\big)b^t ,
   \quad b\in\PP^2(\Z/c\Z),\quad k\in(\Z/c\Z)^\times ,
\]
where a primitive lift of each projective row $b^t$ is chosen.
Write $\LL_p(c)$ for the analogous local family. We count
$H(\Z)\times\SL_2(\Z)$-orbits of $(c,\Lambda,X,Y)$, with $c$ a
positive integer, $\Lambda\in\LL(c)$, and $X,Y$ an orthogonal
isotropic pair over $\Q$ with irreducible $F$ of nonsquare
discriminant. As in \cite{B}, give each orientation weight $1/2$.
Outside $T$ the pair must be integral and primitive in
$\Lambda_p$, meaning that its span over $\Z_p$ is saturated there.
The real weight is $W(\Delta/B^4,c/B,x/B^2)$, with $W$ smooth
of compact support in
\[
           t>0,\qquad d_0 u\ne0,\qquad 4u^3+d_0t^2>0
\]
in coordinates $(d_0,t,u)$.

Write $d\mu$ for the absolute residue differential
$dX\,dY/(dq(X)\,d(-\Tr XY)\,dq(Y))$, using the six off-diagonal
and first two diagonal entries as coordinates. Let $dh$ be Haar
measure on $H(\Q_p)$ as in \cite[\S5]{B}, and put
$v_p^H=\vol H(\Z_p)=(1-p^{-2})(1-p^{-3})$.
For $p\in T$ we use a nonnegative locally constant weight
$\Psi_p(c,\Lambda_p,X,Y)$ of compact support on independent pairs
with $c\in\Z_p\setminus\{0\}$. It is invariant under $H(\Z_p)$
acting on the lattice and pair together and under $\SL_2(\Z_p)$
acting on the pair. Define
\begin{equation}\label{e:Ip}
 I_p(\Psi_p)=\int_{\Z_p}|c|_p^3
  \sum_{\Lambda_p\in\LL_p(c)}
              \int\Psi_p(c,\Lambda_p,X,Y)\,d\mu_p\,dc .
\end{equation}
Here $dc$ is additive probability on $\Z_p$. At $p\notin T$ take
the original integral primitive condition. We may also impose
bounded nonnegative $\SL_2(\Z_p)$-invariant congruence weights
on $(c,F)$, equal to one outside a fixed finite set of primes.
Denote the factor for the locally fundamental condition by
$I_p^0=v_p^H(1-p^{-2})^3$.

\begin{lemma}\label{l:change}
With the conditions above, before sieving outside a finite set,
the weighted count is
\begin{equation}\label{e:arch}
 B^4\prod_p\frac{I_p(\Psi_p)}{I_p^0}
     \sum_{\epsilon=\pm}\frac{3}{2\nu_\epsilon\zeta(2)^2}
 \int_{\epsilon d_0>0}
      \frac{W(d_0,t,u)\,\mathrm{d}d_0\,\mathrm{d}t\,\mathrm{d}u}{\sqrt{4u^3+d_0t^2}}
       +o(B^4),
\end{equation}
where $\nu_+=3$ and $\nu_-=1$. The contribution of $c$ divisible
by $p^2$ for some $p>H_0$ outside $T$ is
$O(B^4/H_0)+o(B^4)$, with a constant independent of $H_0$.
\end{lemma}
\begin{proof}
First suppose the pairs are integral and primitive everywhere.
At $p\in T$ the valuation of $c$ is bounded on the support. Pulling
the test back by the shear therefore gives a congruence test of
bounded level on the original integral pair. Indeed the graph
data have bounded level, and the shear has bounded denominator.
Local constancy on the compact support thus gives a fixed modulus
and finitely many possible tests. Lifting the plane sum to the
corresponding fixed congruence cover gives the average treated
in \cite[\S6]{B}.

We explain why passing to this cover does not affect the
equidistribution argument. On each finite
$H(\Z)$-orbit of lattices the weights are transported by integral
conjugation. The combined integral is thus the probability integral
for the integral stabilizer times the orbit size. We may first pass
to its intersection with the stabilizer of the point on the
congruence cover used for the test. This intersection has finite
index in both groups, which are arithmetic lattices. The normalized
integral is unchanged in passing to it, and the pulled-back function
descends to the closed orbit on the cover. Hence the same
equidistribution theorem applies, even if the test is not invariant
under the full rational stabilizer of the underlying lattice.
The contribution from the cusps is bounded by a fixed multiple of
the absolute bound in \cite[\S\S7--10]{B}. For $p\in T$ the
integrand in \eqref{e:Ip} is periodic in $c$ since $v_p(c)$ is
bounded on the support. For congruences on $(c,F)$ outside $T$,
periodicity follows from \cite[\S11.2]{B}. We now sum over $c$ and
remove the two auxiliary splitting conditions as in \cite[\S11]{B},
obtaining \eqref{e:arch}.

We now reduce the general case to that of integral primitive
pairs. Choose a fixed integer $m$ supported on $T$ such that
$mX,mY\in\Lambda$ for every pair in the support. The index $n$ of their span in its
saturation has bounded valuations at $T$ by compactness and
independence, and is supported on $T$. For each of the finitely many
$n$, take an oriented basis $Z$ of the saturation. The original
pair has the form $ZA/m$ with $\det A=n$, where $A$ ranges over
integral matrices modulo right $\SL_2(\Z)$. These classes are the
index-$n$ sublattices of $\Z^2$. Summing the weights over them
gives an invariant congruence weight on $Z$. The exterior product of the two vectors
is multiplied by $r=n/m^2$, so $\Delta,x,y$ are multiplied by
$r^6,r^2,r^3$. Irreducibility and the discriminant square class
are unchanged. The real integral for the transformed weight is
$r^{-5}$ times the original integral.

At $p\nmid mn$, the matrix $A/m$ differs from $\diag(r,1)$
on the right by an element of $\SL_2(\Z_p)$. Thus the transformed
tests are still congruence weights and the integral is unchanged,
since $r$ is a unit. At $p\mid mn$ the substitution scales $d\mu_p$
by $|r|_p^5$. The numerator scales by $|r|_p^8$ and the three
quadratic equations by $|r|_p^3$. The local matrices of determinant
$n$ modulo right $\SL_2(\Z_p)$ are the local sublattices just
counted, independently at each prime by the Chinese remainder
theorem. In integrating over primitive $Z$ we may equivalently
use representatives for the left action. To see this, average
over changes of basis of $Z$ and over right changes of basis of
the resulting pair. Both sums then give the same integral over
the compact set of integral matrices of determinant $n$. The
Haar measure gives either kind of coset mass one, since conjugation
by any invertible matrix has determinant one on $\mathfrak{sl}_2$.
With representatives for the left action, each pair of the
prescribed index occurs exactly once by saturation. Thus the correction
to the local integral is $|r|_p^{-5}$. The product formula cancels
all these corrections. Summing over $n$ proves the assertion.
For the last bound we apply \cite[Corollary~7]{B} to each of
the finitely many possible indices of saturation.
\end{proof}

\subsection{Giving each local orbit weight one}

For each $p\in T$ we wish to count a rational orbit with weight
$\psi_p$, regardless of the number of integral orbits it contains. For a
sufficiently large fixed $j$, restrict $X,Y$ to $p^{-j}L_p^{\rm mat}$
where $L_p^{\rm mat}=\sll_3(\Z_p)$. On the support of $\psi_p$
let $m_p$ be the number of $H(\Z_p)$-orbits in this box in the
given rational fibre. It is positive, finite and locally constant.
Indeed, the smooth torsor has local analytic sections about every
soluble point, and compactness of the invariant support gives a
uniform box meeting every fibre. In a local trivialization the part
over a compact open neighbourhood in the box is compact open.
Its fibres in $H(\Q_p)$ are therefore locally constant finite
unions of cosets of $H(\Z_p)$. The number is unchanged by
$\SL_2(\Z_p)$ since the box is invariant.

Take $\Psi_p$ equal to
$\psi_p/(m_p\#\LL_p(c))$ in this box and zero elsewhere.
Since we impose no condition on the lattice at $p$, summing
over the local lattices and integral conjugacy classes gives
exactly $\psi_p$.
Globally this counts each compatible tuple of local orbits once
for a fixed representative $F$ and invariants $c,x,y$. Indeed
Lemma~\ref{l:norm} and the Hasse norm theorem give a rational pair
when all the local conditions hold. At infinity a norm always
exists. The rational stabilizer of the pair is trivial, and
$H$ has class number one, by taking a basis of the rank-three
lattice determined by the local lattices up to homothety.
Thus prescribed integral conjugacy classes patch uniquely up to
$H(\Z)$. The graph choices patch by the Chinese remainder theorem.
Outside $T$ at locally fundamental discriminants, \cite[Proposition~10]{B}
gives a single local orbit exactly when $(\beta)$ is the cube of
a primitive integral ideal there. A non-Galois cubic field gives
two oriented binary cubic classes, both with trivial stabilizer.
This accounts for the factor $1/2$.

\subsection{The local integral}

Let $\Omega_p$ be the set of allowed binary cubics at $p\in T$,
with additive measure $dF$ of total mass one on $\Z_p^4$. We claim
\begin{equation}\label{eq:localfactor}
       \frac{I_p(\Psi_p)}{I_p^0}
       =\frac{\vol(\Omega_p)}{(1-p^{-2})^2}
                                      \frac{|L_p|}{|\U_p|}.
\end{equation}
The torsor differential \cite[(18)]{B} is
$|c|_p^{-3}dh\,dF\,dx/|y|_p$. Thus the factor $|c|_p^3$ in
\eqref{e:Ip} cancels, and the normalized fibre integral contributes
$v_p^H$. For fixed $F$, using an integral basis of the maximal
quadratic order for $d\beta$, we have
\[
   \frac{dc\,dx}{|y|_p}
        =|f|_p^{-1}\left|\frac{d\beta\,dx}
                                 {d(\Nm\beta-x^3)}\right|_p .
\]
Indeed the coefficient of the second integral basis element in
$\beta$ is $fc$. The factors of $2$ in differentiating the norm
and in writing $\beta$ in terms of $y$ cancel also at $2$.

Fix one allowed local class and choose a representative $b_0$
with exponents in $[0,2]$ and norm $x_0^3$. Put
$\beta=f^3 b_0 u$ and $x=f^2 x_0 v$. The remaining measure is
\[
       |f x_0|_p\left|\frac{du\,dv}{d(\Nm u-v^3)}\right|_p,
              \qquad u\in\OO_{K_p}^\times,\quad v\in\Z_p^\times .
\]
Writing $u=v t$ makes this last residue measure simply $dt$
on $v=\Nm t$. As $t$ runs over units the classes $[u]=[\bar t/t]$
are equally distributed on $\U_p$, since the map is a surjective
homomorphism on cube classes. In fact for $[t]\in\U_p$ we have
$[\bar t/t]=[t]$.

To count the chosen class we must have $[u]=1$. The compact
group of such unit pairs $(u,v)$ is the image of the unit group
under
$\xi\mapsto(\xi^3,\Nm\xi)$. To see surjectivity, adjust a cube
root by a rational cube root of unity to give the specified norm,
using that squaring is bijective on $\mu_3(\Q_p)$. The measure
induced from $dt$ is proportional to Haar measure on this group.
Consequently the additional restriction $v_p(c)\le b_p$ leaves
measure
\[
        |f x_0|_p\,\frac{(1-p^{-2})\delta_p([b_0])}{|\U_p|}
\]
for the given class. Here $1-p^{-2}$ is the mass of primitive
vectors and $\delta_p$ includes the requirement of being a
generator. Since $|x_0|_p=a_p^{-1}$, multiplication by
\eqref{eq:weight} cancels both extra factors. Summing over $L_p$
and integrating over $\Omega_p$ proves \eqref{eq:localfactor}.

\subsection{The sieve outside the prescribed primes}

It remains to sieve for locally fundamental discriminants outside $T$.
Take $H_0$ larger than $3$ and all primes in $T$, and first sieve up
to $H_0$. By Lemma~\ref{l:change} we may discard the $c$ divisible
by $p^2$ for some $p>H_0$. In the remaining error write
$\Delta=df^2n^2$ with $d$ fundamental, $n>1$, and every prime
dividing $n$ greater than $H_0$.
Here the prescribed $f$ is unchanged
because the local forms at $T$ are maximal with the specified
quadratic resolvent. The bound of \cite[\S15]{B} for this error
is unchanged up to a fixed factor. We explain why.

For $p^e\Vert n$ put $k_p=v_p(\operatorname{cont} F)$. We have
$2k_p\le e$. The local multiplicity bound of \cite[Proposition~27]{B}
is $O((1+e)^4p^{\lceil4k_p/3\rceil})$. The bound for cubic orders
in \cite[(62)]{B} is
\[
       \ll_T h_3(d)\prod_{p^e\Vert n} C_1(1+e)^2
                                          p^{\lfloor(e-2k_p)/3\rfloor}.
\]
Indeed at the fixed primes we require maximality, and the
additional conductor in the ray class bound is fixed. The quadratic
mark bound of \cite[(63)]{B} is
\[
        \ll_{T,W} h_3(d)\prod_{p^e\Vert n} C_2(1+e)p^{\lfloor e/3\rfloor}.
\]
Here $\beta=(y+cfn\sqrt d)/2$. To obtain the latter bound, we
factor $(\beta)$ as an auxiliary ideal times the cube of a
primitive ideal, including in the auxiliary ideal the entire
part of $(\beta)$ above $T$. The exponents at these primes are
bounded by our generator condition. The projective line conditions at
$p\mid n$ and the primitive vector estimate used in \cite[\S15.3.2]{B}
then apply, since the covolume changes by at most a fixed factor.
At $T$ the normalized orbital weights are bounded.

The sum of the three exponents at $p^e$ is at most $e$ and is zero
for $e=1$. Thus, after summing over $d$ by
$\sum_{|d|\le Y}h_3(d)^2\ll Y$ from \cite[Theorem~4]{B}, the error is at most a constant
times
\[
 B^4\left(\prod_{p>H_0}
 \left(1+\frac{C_3}{p^2}+\sum_{e\ge2}\frac{C_3(1+e)^8}{p^e}\right)-1\right)
                       \ll B^4/H_0.
\]
This proves the required sieve. In particular \eqref{e:arch} holds
with the product restricted to $T$ when local fundamentality is
imposed elsewhere.

\section{Removing the mark}\label{s:unmark}

\subsection{A bound for short vectors}

To recover the number of classes from the count of marked classes,
we first bound the number of lattices $M$ having an unusually
short vector. If a nonzero vector of $M$ has $c=0$, then
$\beta\in\Q^\times$ and $\beta^2=x^3$. Hence $\beta$ is a
rational cube and $[\alpha]=1$. We measure length in the maximum norm at real
embeddings and by the ordinary absolute value at a complex embedding.
Write $\ell(M)$ for the shortest nonzero length.

\begin{lemma}\label{l:short}
For $0<\rho\le1$, the number of pairs $(C,[\alpha])$ in
Theorem~\ref{t:transfer} with $[\alpha]\ne1$,
$B^4\le|\Delta|\le2B^4$ and $\ell(M)\le\rho B$ is
\[
                   \ll_T B^4(\rho^2+B^{-\eta})
\]
for some $\eta>0$. Constants here and below may depend on the
fixed local data.
\end{lemma}
\begin{proof}
Choose a shortest vector with $c>0$. It is primitive, and
$c\le2\rho^3 B$, $|x|\le\rho^2 B^2$. The difficulty is that a
shortest vector need not satisfy our local conditions at the
primes in $T$. We show that, after changes by bounded factors
supported on $T$, we may nevertheless apply the estimate of
\cite[Theorem~22]{B} for small $c$.

By Lemma~\ref{l:norm} and the Hasse norm theorem a rational pair
exists. At $p\notin T$ we choose the integral primitive representative
in its graph lattice, as in \cite[Proposition~10]{B}.
At each $p\in T$ we prove the following assertion. After local
conjugation one can choose a graph lattice of level $p^{e'}$ such
that $e'-v_p(c)$ is bounded, and the pair, multiplied by a bounded
power of $p$, lies in this lattice with bounded saturation index.

Indeed the prescribed forms range over a compact set with
discriminant bounded away from zero. We use finitely many local
charts for the multipliers in Lemma~\ref{l:norm}, choosing a unit
basis change over $\Z_p$ so that the leading coefficient is
bounded away from zero in each chart. After passing to a fixed
splitting field in a chart the diagonal entries vary continuously,
with bounded changes between the two systems of bases. The
possible $\beta$ lie in a compact set avoiding zero as an element
of the quadratic algebra. This follows from primitivity of $z$
and the bounded exponents of $\ga$. Thus if $K_p$ is split at
least one component of $\beta$ has bounded valuation. If it is a
field both conjugates have bounded valuation.

We may choose the scaled off-diagonal entries of $P$ in the proof
of Lemma~\ref{l:norm} to be bounded. In the quadratic field case
the two valuations of $\beta$ and that of $x$ are bounded, and
a norm preimage $u_0$ can be chosen with bounded valuations
in every factor. This follows at once in a field by taking norms,
and in a split cyclic algebra by using $(\beta,1,1)$. Formula
\eqref{eq:unitary} then gives the desired entries. In the split quadratic case choose the cycle
whose product has bounded valuation in the same manner, and
obtain the opposite entries by dividing $x$ by the first entries.
This works even when $x$ tends to zero.

If $v_p(c)$ stays bounded, so do $P^{-1}$ and the pair. Its wedge
is bounded away from zero by the discriminant condition, so the
ordinary lattice of level one suffices after a bounded dilation.
It remains to consider $c$ tending to zero $p$-adically. In any
limit $\beta$ is a nonzero scalar and $x\ne0$. Thus all six
off-diagonal entries of $P$ in embedding coordinates are nonzero.
The limiting matrix has rank two, and its right and left kernel
vectors have all three coordinates nonzero. This follows from
the zero diagonal and the nonzero opposite products.

Using a nonvanishing two-rowed minor, make bounded changes of
source and target bases with bounded inverses so that
$P=\diag(c,1,1)$. These changes may be made continuously near each
limit by elimination, with determinant ratio one. They act on
$X,Y$ by simultaneous conjugation. Write
\[
       X_i=M_iP^{-1}=\begin{pmatrix}a_i&r_i\\ v_i/c&B_i\end{pmatrix},
          \qquad X_1=X,\quad X_2=Y.
\]
All the displayed blocks before division by $c$ are bounded,
including $a_i$ by tracelessness. The columns $v_1,v_2$ and the
rows $r_1,r_2$ are both independent at the limit. Indeed the
multipliers applied to the right kernel vector are independent
because the two diagonal columns are independent and all kernel
coordinates are nonzero. Their first coordinates in the new basis
vanish at the limit. The same proof using the left kernel gives
the assertion for the rows.

Put $R=(r_1^t,r_2^t)$ and $V_0=(v_1,v_2)$. The isotropy equations
give $R^t V_0+V_0^t R=O_p(c)$, where $O_p(c)$ means $c$ times a
bounded matrix. The inverses are bounded on a neighbourhood of
each limit. Thus
\[
      V_0=\lambda\begin{pmatrix}0&-1\\1&0\end{pmatrix}R+O_p(c)
\]
with $v_p(\lambda)$ bounded in both directions, including at $2$.
Here one takes the alternating part of $V_0R^{-1}$.
Consequently, with $e'=v_p(c/\lambda)$, the lower left columns
are the graph shear of the top rows at level $p^{e'}$, up to a
bounded integral denominator. A bounded dilation puts the pair
in this graph lattice. The top rows are unchanged by the shear
and their minor bounds the saturation index. Compactness gives
uniform bounds in the finitely many neighbourhoods. This proves
the local assertion.

Choose a positive integer $c'$ by using these levels at $T$ and
the original levels elsewhere. The possible ratios $c'/c$
belong to a fixed finite set, and changing the unit part of the
level does not change a local graph family. Patch the local
conjugations by class number one as before. After multiplying
by a bounded integer supported on $T$ and saturating the span,
we obtain a primitive pair at level $c'$. The change on the
two columns has determinant $r>0$ in a fixed finite set. Its
new discriminant and $x$ are
\[
          (c'/c)^4r^6\Delta,\qquad (c'/c)^2r^2x .
\]
The multiplicity of this construction is bounded. Indeed, to
reverse the saturation we need only choose a sublattice of bounded
index up to oriented basis, and there are only a bounded number
of choices for the dilation and for $c'/c$. The recovered invariants
determine the field and the class of $\beta$, hence of $\alpha$,
up to conjugation. Put $B'=(c'/c)r^{3/2}B$ and
$R=2^{1/3}r^{-1/2}\rho$. The new discriminant has absolute
value between $(B')^4$ and $2(B')^4$, and
$c'\le R^3B'$ and $|x'|\le R^2(B')^2$. Since $r$ and $c'/c$
range over fixed finite sets, \cite[Theorem~22]{B} gives the
asserted bound.
\end{proof}

\subsection{The mean for a fixed family}

Choose smooth nonnegative functions $\Phi$ on $\R_{>0}$ and
$W_0$ on $x_0>0,\ c_0>0,\ 4x_0^3+\epsilon c_0^2>0$, of compact
support and not identically zero. Here $\epsilon$ denotes the
sign of $\Delta$. Set
\[
 A_\epsilon=\frac{2}{\nu_\epsilon\zeta(2)}
       \int\frac{W_0(x_0,c_0)\,dx_0\,dc_0}
                        {\sqrt{4x_0^3+\epsilon c_0^2}},
 \qquad
 P_T=\prod_{p\in T}\frac{\vol(\Omega_p)}{(1-p^{-2})^2}.
\]
Give each mark satisfying the stated local restrictions the weight
\begin{equation}\label{e:wmark}
 \Phi(|\Delta|/B^4)\frac{1}{R^2}
 W_0\left(\frac{x}{R^2\sqrt{|\Delta|}},
          \frac{c}{R^3|\Delta|^{1/4}}\right)
                  \prod_{p\in T}\psi_p .
\end{equation}
Let $S_R(B)$ be the sum of these weights over the fields $C$ in
our family, the classes in $\Bcal_L(C)$ (including the identity),
and their primitive marks. This is precisely the weighted count
of Section~\ref{s:analytic}. Indeed,
given the invariants, $\beta/f^3$ has the factorization
\eqref{e:factor} with integral primitive cube-root ideal.
After choosing the representative of its class, one recovers
$z$ uniquely since $\mu_3(K)=1$. In the other direction
\eqref{e:quadraticmark} gives the invariants. The omitted fields with $d=-3$
have bounded discriminant for fixed $f$.

For every fixed $R\ge1$, \eqref{e:arch} and \eqref{eq:localfactor}
give, on substituting $u=R^2\sqrt{|d_0|}\,x_0$ and
$t=R^3|d_0|^{1/4}c_0$,
\begin{equation}\label{eq:markedlimit}
  \lim_{B\to\infty}\frac{S_R(B)}{B^4}
    =\frac{9}{2\pi^2} A_\epsilon P_T
       \prod_{p\in T}\frac{|L_p|}{|\U_p|}
                     \int_0^\infty\Phi(v)\,dv .
\end{equation}
We next let $R\to\infty$. On the lattice
$|\Delta|^{-1/4}M$ the function in the mark is the pullback
of $W_0$ by $(u,v)\mapsto(uv,u^3-v^3)$ in the real case and
$z\mapsto(|z|^2,2\Im z^3)$ in the complex case, evaluated at
scale $R$. These pullbacks are compactly supported. Their area
integrals are $\kappa_\epsilon\zeta(2)A_\epsilon$ by the
two changes of variables of \cite[\S2.3]{B}.

On any compact set of normalized lattices the primitive sum,
divided by $R^2$, tends uniformly to
\[
   \frac{\kappa_\epsilon\zeta(2) A_\epsilon}
        {\zeta(2)\operatorname{covol}(|\Delta|^{-1/4}M)}
             \prod_{p\in T}\delta_p([\alpha]).
\]
Indeed, the local restrictions giving the factors $\delta_p$ are
congruences of bounded level on the primitive vectors. Applying
M\"obius inversion, we obtain the asserted uniformity for any
fixed finite set of divisors by Riemann summation on residue
classes. For divisors greater than
$U$ the normalized tail is $O(1/U)$ on the compact set by
counting nonzero lattice points of length $O(R/m)$ for each
$m>U$. The extra factor $fa$ in \eqref{eq:covol} and the
$\delta_p$ disappear on multiplying by \eqref{eq:weight}.
The limit per class, apart from $\Phi$, is therefore $A_\epsilon$.

For the identity class the lattice is $f\OO_K$. At fixed $R$
and large $B$ all vectors in the support would have to be rational,
so $c=0$ and there is no contribution. For all other classes the
normalized sum is uniformly bounded even outside a compact set, since
the number of primitive vectors in a ball of radius $O(R)$ is
$O(1+R^2)$ by the area bound of \cite[\S2.3]{B}. For each
$d$ the ray class bound gives $O_T(h_3(d))$ cubic fields, and
\eqref{e:factor} and the unit theorem give $O_T(h_3(d))$ classes
per field. Thus the total number of classes in our discriminant
range is $O_T(B^4)$ by \cite[Theorem~4]{B}.
Lemma~\ref{l:short} shows that the limsup of the normalized
contribution from shortest lengths at most $\rho$ is $O_T(\rho^2)$.
The remaining lattices range over a compact set by
\eqref{eq:covol}. Thus in \eqref{eq:markedlimit} we may replace
the mark sum by $A_\epsilon(|\Bcal_L(C)|-1)$, taking $B\to\infty$
first, then $R\to\infty$ and finally $\rho\to0$.

The number of cubic fields in this family, with weight
$\Phi(|\Delta|/B^4)$, is asymptotic to
\[
         \frac{3}{2\nu_\epsilon\pi^2}P_T B^4\int_0^\infty\Phi(v)\,dv .
\]
This follows from Davenport--Heilbronn with local conditions,
normalized by the count of fundamental cubic discriminants.
For fixed coefficient congruences and the sieve at the remaining
primes see \cite[Theorem~26, Proposition~29, Lemma~32 and \S8.5]{BST}.
See also \cite{BTT} for the count with prescribed local algebras.
Indeed the density of locally fundamental forms is $(1-p^{-2})^2$
at every prime, and a congruence on the discriminant is just a congruence on
the four coefficients. Within a fixed local algebra the discriminant
is uniformly distributed on its unit-square multiples by the twisted
$\GL_2(\Z_p)$-action. The number of cubic fields of fundamental discriminant is half
the corresponding sum of $h_3(d)-1$. Dividing the weighted sum
of the numbers of nonidentity classes by the weighted number of
fields gives \eqref{e:transfer} for smooth weights.
Positivity and the $O_T(B^4)$ bound on dyadic intervals just
established allow approximation of the sharp cutoff, including
the initial interval. This proves Theorem~\ref{t:transfer}.
\hfill$\square$

\section{The average size of the 3-torsion subgroup}\label{s:end}

\subsection{The conductor tail and the two exceptional resolvents}

In passing from Theorem~\ref{t:local} to Theorem~\ref{t:main},
we must bound the contribution of the fields of large conductor.
For $d\ne-3$ and $C$ non-Galois, Proposition~\ref{p:key} and
\eqref{e:factor} give
\[
   h_3(C)\ll 9^{\omega(f)} h_3(d).
\]
Indeed there are at most $3^{\omega(f)}$ choices of $\ga$ for
$\Bcal(C)$, and each contributes at most $\nu h_3(d)$ classes.
The number of such fields of discriminant $df^2$ is
$\ll 9^{\omega(f)} h_3(d)$ by the ray class sequence for $K$.
Away from $3$ each residue field contributes at most three
cubic characters and principal units contribute none. Above $3$
the cube indices are bounded absolutely since the local degrees
are at most two. Hence
\begin{equation}\label{eq:ctail}
  \sum_{\substack{|\Delta|\le X\\f>Y}} h_3(C)
     \ll X\sum_{f>Y}\frac{81^{\omega(f)}}{f^2}
     \ll_\eps X Y^{-1+\eps},
\end{equation}
where we have so far omitted the fields with exceptional
resolvent. Here we have used only the upper bound for the
quadratic second moment \cite[Theorem~4]{B}, which also follows
from \cite{P}.

We treat the two exceptional cases together. For cyclic cubic
fields put $K=\Q$, $N=C$, and $f=\sqrt{\Delta}$, the conductor.
For $d=-3$ take $K=\Q(\sqrt{-3})$ and $N$ as before. In either
case $N/K$ is cyclic cubic. At each fixed $f$ there are $O_\eps(f^\eps)$
possibilities by the same ray class argument. We show that
$h_3(C)\ll_\eps f^\eps$ as well.

Put $A=\Cl(N)/3\Cl(N)$ and let $\sigma$ generate $\Gal(N/K)$.
The subextension of the unramified elementary abelian $3$-extension
of $N$ corresponding to $A/(\sigma-1)A$ is abelian over $K$.
Indeed its Galois group over $K$ has central kernel and cyclic
quotient. It has exponent dividing nine and is unramified away
from primes over $f$. The ray class sequence, now using ninth
powers, gives
$\dim_{\F_3} A/(\sigma-1)A\ll 1+\omega(f)$.
Since $(\sigma-1)^3=0$ on $A$, its dimension is at most three
times this bound. Extension of classes from $C$ to $N$ is
injective on $3$-torsion since $[N:C]$ is one or two.
The total contribution from both exceptions is therefore
$O_\eps(X^{1/2+\eps})$.

\subsection{Local and global averages}

Apply Theorem~\ref{t:transfer} with $L_p=\Ncal_p(C)$ at $p\in S$
and $\U_p$ elsewhere. Lemma~\ref{l:index} gives \eqref{eq:desired},
and Proposition~\ref{p:key} now proves Theorem~\ref{t:local}.
At a prescribed prime outside $S$ the unit condition is unchanged,
so the same proof covers the additional specifications.

To deduce Theorem~\ref{t:main}, we first sum over $f\le Y$,
which gives a finite union of the families in
Theorem~\ref{t:local}, and then let $Y$ tend to infinity.
By the ray class bound, the estimate \eqref{eq:ctail} holds
also with $h_3(C)$ replaced by $3^s+3^t/(3\nu)$. It therefore
suffices to average the two terms in this last expression.

At each prime the masses of the unramified, partially ramified
and totally ramified maximal cubic algebras are $1,p^{-1},p^{-2}$,
respectively, for the weights $1/(|\Aut|\,\disc_p)$, with $\disc_p$
the positive discriminant power of $p$. These masses and their
independence for finitely many primes follow from \cite{BST,BTT}.
Thus the probability of total ramification is $1/(p^2+p+1)$.
For $p\ne3$ tame inertia shows that the totally ramified field
is cyclic exactly for $p\equiv1\bmod3$. At $3$ there are three
totally ramified cyclic cubic extensions. Indeed
$\Q_3^\times/\Q_3^{\times3}$ has dimension two, and of its four
character lines one is unramified. Each remaining line has
conductor $9$ and gives discriminant $3^4$. Their combined mass
is $3/(3\cdot3^4)=1/81$, hence their probability is $1/117$.

It follows that the means of $3^s$ and $3^t$ are $G$
and $T$, respectively. This proves Theorem~\ref{t:main}.
In particular, since the two signatures occur in the ratio $1:3$,
the average over all cubic fields is
$G+5T/18\approx1.55955$.

\section{Cube roots of the different in cubic orders}\label{r:classes}

We shall deduce Theorem~\ref{r:different} from a more general
result on the number of cube roots of the different in the
class groups of cubic orders. For an order $R$ in $C$, let
\[
             R^\vee=\{x\in C:\Tr_{C/\Q}(xR)\subseteq\Z\}
\]
be its codifferent. Recall that $R$ is Gorenstein if $R^\vee$ is
invertible. For such an order put
\[
       q(R)=\#\{[L]\in\Pic R:[L]^3=[R^\vee]\}.
\]
Inversion gives the same number for the different. In particular,
$q(\OO_C)=q(C)$. If $\delta_p$ generates $R_p^\vee$ over
$R_p=R\otimes\Z_p$, set
\begin{equation}\label{r:np}
  n_p(R)=[\Z_p^\times:\Nm R_p^\times]\,
            \ind_{(\disc R)\Nm\delta_p\in\Nm R_p^\times},
         \qquad q_0(R)=\prod_p n_p(R).
\end{equation}
Here the norm is from $C_p=C\otimes\Q_p$ to $\Q_p$. The product
is independent of the choices of the $\delta_p$, and all but
finitely many factors are one. Note that $n_p(R)$ may depend on the unit part of $\disc R$.
We shall prove the following theorem.

\begin{thm}\label{r:cancel}
Fix positive integers $f,m$ and a sign. Let $C$ run over non-Galois
cubic fields of discriminant $\Delta=df^2$, where $d\ne-3$ is a
fundamental discriminant of the given sign. Let $R$ run over the
Gorenstein orders of index $m$ in $\OO_C$. Then
\begin{equation}\label{r:cancelmean}
     \sum_{\substack{C,R\ {\rm as\ above}\\0<|d|\le Y}}
                         \big(q(R)-q_0(R)\big)=o(Y).
\end{equation}
We may prescribe the isomorphism classes of the pairs
$(\OO_{C_p},R_p)$ at finitely many primes and impose any fixed
congruence conditions on $d$.
\end{thm}

For example, if $m=f=1$, then $q_0(R)=1$, since the norm on
units is onto at every prime. For a nonmaximal order, or in
the presence of total ramification, whether $q_0(R)$ vanishes
may depend on the residue class of $d$.

\subsection{The characters obtained from the ground field}

By orthogonality of characters of the finite group $\Pic R$,
\begin{equation}\label{r:orth}
                 q(R)=\sum_{\substack{\chi\in(\Pic R)^\vee\\\chi^3=1}}
                                      \chi(R^\vee).
\end{equation}
Indeed the annihilator of these characters is $(\Pic R)^3$, and
their number is $|\Pic(R)[3]|$. We view $\chi$ as an idelic
character of $C$ trivial on $\prod_p R_p^\times$, using the
convention that $(z_p)_p$ represents the ideal with completions
$z_pR_p$. We call $\chi$ a \emph{norm character} if it is the
composition of a cubic character of $\Q$ with the norm. We include
the trivial character among the norm characters.

We claim that the norm characters contribute precisely
$q_0(R)$ to \eqref{r:orth}. To see this, consider the map
\begin{equation}\label{r:normmap}
 \Pic R\longrightarrow\prod_p \Z_p^\times/\Nm R_p^\times,\qquad
       [L]\longmapsto\left(\frac{\Nm z_p}{\Nm_R L}\right)_p,
       \qquad L_p=z_pR_p ,
\end{equation}
where $\Nm_R L$ denotes the positive index of $L$ relative to $R$.
Since signs are norms, this map is well defined.
To see that it is surjective, choose a progression of primes $\ell$ such that $\ell^{-1}$ gives
the desired tuple at the finitely many relevant primes. We may
require $\ell$ to have a degree-one prime in $C$. Indeed the only
possible nontrivial intersection of the normal closure of $C$ with
the cyclotomic field defining the progression is the quadratic
resolvent of $C$. Permutations of both signs fix a letter, so
Chebotarev's theorem applies. A prime ideal above $\ell$ of norm
$\ell$, prime to $m$, gives the required class.

The group on the right of \eqref{r:normmap} has exponent dividing
three, since rational units have norm equal to their cube.
Its characters pull back to exactly the norm characters, as one
sees by specifying the Dirichlet character on the local unit
groups and applying the product formula. Since
$\Nm_R R^\vee=1/|\disc R|$, the claim follows by orthogonality.

\subsection{The remaining characters}

It remains to show that the other characters contribute $o(Y)$
in all. Let $T$ be a finite set containing all primes at which we
prescribe local data and all primes dividing $6mf$ or a congruence modulus.
After a finite subdivision we may fix the local algebras and the
local types of the orders at all $p\in T$. We discard incompatible specifications,
in particular those for which $v_p(\disc C_p)\ne v_p(d)+2v_p(f)$.
We may thus assume that the prescribed quadratic completions and
congruences define a positive-density family of fundamental
discriminants. Write $\OO_p=\OO_{C_p}$, and normalize
multiplicative Haar measure on $C_p^\times$ by
$\vol(\OO_p^\times)=1$. Put
\[
 W_p(\alpha_p)=\sum_{R_p}
       \frac{\ind_{\alpha_pR_p=R_p^\vee}}{\vol(R_p^\times)},\qquad
 \mathscr F_p(C_p,\chi_p)=
    \int_{C_p^\times}W_p(\alpha_p)\chi_p(\alpha_p)\,d^\times\alpha_p ,
\]
where we sum over the actual suborders of the given type and index
$p^{v_p(m)}$ in $\OO_p$. Outside $T$, $W_p$ is the characteristic
function of the generators of the codifferent of $\OO_p$.
Each $W_p$ is locally constant, compactly supported and invariant
under automorphisms of $C_p$ and multiplication by scalar units.
By taking discriminants we see that its support is contained in
\[
              v_p(\Nm\alpha_p)=-v_p(\Delta)-2v_p(m).
\]
The contribution of $R_p$ to the integral is zero unless
$\chi_p$ is trivial on $R_p^\times$, in which case it is
$\chi_p(\delta_p)$.
The local orders patch uniquely and $C$ has no nonidentity
automorphism. Thus the sum in \eqref{r:cancelmean} equals
\begin{equation}\label{r:sum}
   \sum_{\substack{C\ {\rm as\ above}\\0<|d|\le Y}}
     \ \sum_{\substack{\chi^3=1\\ \chi\text{ not a norm character}}}
                        \prod_p\mathscr F_p(C_p,\chi_p),
\end{equation}
where $\chi$ runs over Hecke characters of $C$ of order dividing
three. For any $C$, only finitely many characters contribute.
Up to multiplication by norm characters we can describe these
characters by pairs of cohomology classes. We count the pairs
first without weights and then with the weights in \eqref{r:sum}.

\subsection{The permutation module}

\newcommand{\kk}{\mathbb F_3}
We write our characters additively, with values in the field
$\kk$ of three elements. In evaluating the integrals we identify
$j\in\kk$ with $\zeta^j$, where $\zeta=e^{2\pi i/3}$.
Put $M=\kk(\chi_d)$, with $\chi_d$ the quadratic character
of $\Q(\sqrt d)$. To a nonzero class $b\in H^1(\Q,M)$
there corresponds a cubic field $C$ whose three embeddings
$\Omega$ may be numbered so that
\[
                  \sigma j=\chi_d(\sigma)j+b_\sigma .
\]
Conversely, each such field gives two classes $b,-b$.

By class field theory and Shapiro's lemma a cubic character
of $C$ is a class in $H^1(\Q,\kk^\Omega)$. The trace of its
cocycle, obtained by summing the three coordinates, corresponds
to the character restricted to the ideles of $\Q$. This trace
is zero for every contributing character. Indeed the invariance
under scalar units makes its restriction unramified everywhere,
and $\Q$ has no nontrivial everywhere unramified cubic character.
Since the target has trivial action, the trace is identically
zero for every representative.

The functions on $\kk$ with sum zero are precisely the linear
polynomials. Thus our cocycle takes the form
\begin{equation}\label{r:Z}
                Z_\sigma(j)=t_\sigma+j a_\sigma,\qquad
       a\in Z^1(\Q,M),\qquad dt=b\cup a .
\end{equation}
Adding the coboundary of
$u_0+u_1j+u_2j^2$ changes the slope by $du_1+u_2 b$, as is
seen by substituting $\chi_d(\sigma)(j-b_\sigma)$ for $j$.
Thus the slope determines a class modulo the line of $b$.
A zero class modulo that line means exactly a norm character,
since constant cocycles pull back under the norm. Once the
representatives $b,a$ are fixed, distinct solutions $t$ give
distinct characters. Indeed a coboundary with zero slope has
$u_2=0$ since $b$ is nontrivial, then $u_1=0$ since $\chi_d$
is nontrivial. For each of the two choices of $b$ there are three choices
of $a$ in a given coset of the line spanned by $b$. Thus each
nonnorm character of trace zero occurs six times as we sum over
independent pairs $b,a$. Here the numbering of the embeddings
changes with the representative of $b$.

\subsection{The local conditions}

For $p\in T$ let $\mathcal B_p$ be the subset of $H^1(\Q_p,M)$
giving the prescribed local cubic algebra. Put
\[
 V_p(b)=\ker\left(H^1(\Q_p,M)\xrightarrow{b_p\cup\ }
                                    H^2(\Q_p,\kk)\right).
\]
It contains $b_p$ by skew symmetry and depends only on the
local orbit of $b_p$ up to sign. Outside $T$, take both
$\mathcal B_p$ and $V_p(b)$ to be the unramified subgroup.
At infinity take the zero group. All local class spaces here
are viewed through the fixed quadratic character. In particular
the local algebra specifies $b_p$ up to sign, by the affine
action on its three embeddings.

We claim that an independent pair $b,a$ arises in
\eqref{r:Z} from a character unramified outside $T$, with the
prescribed cubic algebras at $T$, if and only if
\begin{equation}\label{r:pairs}
          b_p\in\mathcal B_p,\qquad a_p\in V_p(b)
                    \quad\text{for all }p.
\end{equation}
We have yet to impose the conditions on the character at $T$.

The necessity at $T$ follows from $dt=b\cup a$.
Outside $T$ the splitting field is
unramified over the quadratic field by the conductor formula.
At an unramified prime of that quadratic field outside $T$
inertia therefore acts trivially on $\Omega$, and an unramified
character gives zero on inertia in every coordinate. At a
ramified prime of the quadratic field both local classes are
zero by the local Euler characteristic formula.

Conversely, suppose that \eqref{r:pairs} holds. Then the cup
product vanishes locally at every place. Restricting to
$E=\Q(\zeta)$, applying the local-global theorem for the Brauer
group, and corestricting back to $\Q$, we see that it vanishes
globally. Fix a solution $t$.
Locally outside $T$, renumbering the letters and adding the
coboundary of a linear function of $j$ allow us to take $b,a$
unramified, or both zero at a ramified prime of the quadratic
field. With these representatives we may compare the resulting
constant term with an unramified solution, which exists by
cohomological dimension one of the residue field. The difference is a local scalar
character. Its inertia restriction can be canceled by a rational
cubic Dirichlet character at that prime. Only finitely many
corrections are needed.

Fix one solution giving a character $\chi_0$ unramified outside
$T$. All such solutions are obtained by multiplying $\chi_0$
by $\lambda\circ\Nm$ for rational cubic characters $\lambda$
unramified outside $T$. Indeed, two solutions differ by a scalar character. This
character is unramified outside $T$ since the norm on units is
surjective there, the cubic algebra being unramified or having
a rational factor.

\subsection{The number of pairs}

Let $m_v^0=|M(\Q_v)|$, and put
\[
          P_b=\prod_v\frac{|\mathcal B_v|}{m_v^0},
      \qquad P_a=\prod_v\frac{|V_v(b)|}{m_v^0}.
\]
These ratios are fixed in the family. For $p\notin T$ both
are one, since the unramified subgroup
$M^{I_p}/(\operatorname{Frob}_p-1)M^{I_p}$ has order $m_p^0$,
where $I_p$ denotes inertia. At infinity $m_\infty^0=\nu$, which is $3$
for $d>0$ and $1$ for $d<0$. Write $h_3(d)=|\Cl(\Q(\sqrt d))[3]|$.

\begin{lemma}\label{r:total}
Averaged over the fundamental discriminants $d$ with the
prescribed sign, quadratic completions and congruences, the
number of independent ordered pairs in \eqref{r:pairs} is
$P_bP_a$ in the limit. The denominator counts all such $d$,
including those with no cubic field of the prescribed type.
\end{lemma}
\begin{proof}
First the mean number of nonzero $b$ is $P_b$.
For fundamental cubic discriminants without local restrictions
this is $1/\nu$ by Davenport--Heilbronn. At a prescribed
prime the mass of the given cubic algebra is
$p^{-v_p(d)-2v_p(f)}/|\Aut C_p|$, relative to total mass
$1+p^{-1}$ for cubic algebras without total ramification.
The change of discriminant bound by $f^2$ cancels the factors
$p^{-2v_p(f)}$. The corresponding quadratic mass is
$p^{-v_p(d)}/2$, relative to the same total mass $1+p^{-1}$.
Thus the local ratio is $2/|\Aut C_p|=|\mathcal B_p|/m_p^0$.
This uses the mass formula with local specifications
\cite{BST,BTT}, including at $2$ and $3$. Congruences inside
a unit square class have the same relative densities in the
two counts by the change of variables in Section~\ref{s:unmark}.

Now fix $b\ne0$. Write $V$ for the group of global classes
satisfying the local conditions $V_v(b)$, and $V^\perp$
for the group with dual local conditions in the Tate dual
module $M^\vee$. By the global duality formula
\cite[Theorem~2.18]{W},
\[
                        |V|=P_a |V^\perp|.
\]
Neither module has nonzero global invariants. Identifying
$H^1(\Q_p,M^\vee)$ with cube-norm classes of the quadratic
algebra $\Q_p(\sqrt d)$, the dual local condition is contained
in the norm subgroup from the splitting field. Indeed $b_p\in V_p(b)$,
and the sum of the local invariants after restriction to the
quadratic algebra is twice the original invariant. In the split
case both components are equal. Over this algebra the pairing
with $b_p$ evaluates the character of the
cyclic extension on the cube class, by local reciprocity. Its vanishing
is the norm condition. Outside $T$ the dual condition is the unit
condition. At every finite prime the valuation map gives
$|\A_p/\U_p|=m_p^0$, so perfect local duality gives
\[
            \frac{|V_p(b)^\perp|}{|\U_p|}
                          =\frac{m_p^0}{|V_p(b)|}.
\]
These assertions include the prime $3$. Thus Theorem~\ref{t:transfer}
gives
\[
              \av_C(|V^\perp|-1)=
                         3\nu\prod_{p\in T}\frac{m_p^0}{|V_p(b)|}=\frac{3}{P_a}.
\]
It follows that the average size of $V$ is $P_a+3$. Omitting the three
multiples of $b$ leaves, on average, $P_a$ choices of $a$
independent of $b$. Since each field gives two choices of $b$,
the desired average is $P_bP_a$.
\end{proof}

\section{A character of a cubic field and a pair of matrices}\label{s:forms}

Having counted the pairs $b,a$, we now wish to evaluate
the corresponding characters. For this we must determine the
constant term of the cocycle in \eqref{r:Z}. We shall see that, after summing over the
characters coming from $\Q$, this term may be read off from
a change of basis in a three-dimensional Hermitian space.

\subsection{The two binary cubic forms}

For this part of the proof we use the quadratic field
\[
  K=\Q(s),\qquad s^2=-3d/16,\qquad D=\disc K,\qquad
  s=\eta\sqrt D .
\]
Thus $K$ is the reflection of the quadratic resolvent of $C$.
We choose $\eta>0$ and fix its value by subdividing at $3$.
Write $\gamma=\zeta-\zeta^2$, so $\gamma^2=-3$.
A bar on an element of $K$ denotes its quadratic conjugate.
Conjugation on $E=\Q(\zeta)$ will be used in taking adjoints.
Write $\chi_K$ for the quadratic character of $K$.

Since $M=\mu_3\otimes\chi_K$, Kummer theory gives
\[
 H^1(\Q,M)=
    \ker(K^\times/K^{\times3}\xrightarrow{\Nm}\Q^\times/\Q^{\times3}).
\]
The same description holds over the completions, allowing
quadratic algebras. For $p\notin T$ the unramified subgroup
corresponds to the unit classes. Indeed, the assertion follows
over the quadratic algebra by the usual Kummer criterion since
$p\ne3$, and restriction is injective also on inertia.
At a ramified prime outside $T$ this subgroup is trivial.

A class $a$ gives an $\SL_2(\Q)$-orbit of cubics
\begin{equation}\label{e:F}
                  F=\frac{\ell^3-\bar\ell^3}{s},\qquad
         \det\binom{\ell}{\bar\ell}=s,\qquad \disc F=-27s^2 .
\end{equation}
Indeed, if $\beta_1$ represents $a$, take
$\ell=\beta_1^{1/3}(e_1 z+e_2 w)$, where $e_1,e_2$ form a basis
of $K$. To obtain $\bar\ell$, use the conjugate basis and choose
a cube root of $\bar\beta_1$ whose product with $\beta_1^{1/3}$
is the specified rational cube root of $\Nm\beta_1$. The determinant condition
can always be imposed by a change of basis. Locally, changing
the specified cube root by $\lambda\in\mu_3(\Q_v)$ amounts to
multiplying the second root and both basis vectors by $\lambda$.
This replaces the linear forms by $\lambda\ell,\lambda^{-1}\bar\ell$
and preserves their determinant. Conversely the two
linear forms are recovered up to inverse cube roots of unity
by factoring the Hessian of $F$. Indeed over an algebraic closure
each binary cubic of this discriminant has the displayed form by
the transitivity on triples of distinct points, or by diagonalizing
the cubic in its Hessian factors. The two orders of these factors
give opposite signs for the cube of the determinant. The condition on
the determinant selects one order. The remaining ambiguity is the
action $(\ell,\bar\ell)\mapsto(\zeta^j\ell,\zeta^{-j}\bar\ell)$.
Galois descent gives the norm-kernel description above. Equivalently
the stabilizer of the zero class in $\SL_2$ is
$\mu_3\otimes\chi_K$ and $H^1(\SL_2)=1$. This description holds
also locally, with stabilizer of order $m_v^0$. Over $\Q$ the
stabilizer is trivial under our exclusions. The three roots,
given by $\zeta^j\ell-\zeta^{-j}\bar\ell=0$, form the affine
torsor of $a$. In particular $F$ is irreducible for $a\ne0$.

For the class $b$, choose a representative $\beta_0$ and write
\[
       (\beta_0)=\ga J^3,\qquad 0\le v_{\mathfrak p}(\ga)<3,\qquad
                              \Nm\ga=A^3.
\]
Here $A$ is a positive integer supported on $T$.
A mark is a primitive element $z_0$ of the rank-two lattice
$J^{-1}$. Put
\begin{equation}\label{e:mark}
 \beta=\beta_0 z_0^3=u^3,\quad \bar\beta=v^3,\quad
 x=uv,\quad y=u^3+v^3,\quad c=(u^3-v^3)/s .
\end{equation}
In this formula $uv$ is rational. In particular
$y^2=4x^3+s^2c^2$. For fixed $b$ the value $\beta$ determines
$z_0$ since $K$ does not contain $\zeta$. Applying \eqref{e:F} to $\beta_0$ gives our second cubic.
Its value at the coordinates of $z_0$ in the chosen basis is
$c$. We use rational bases at the prescribed primes.
Both signs of $c$ will be counted. We work throughout with
$cx\ne0$, omitting the null set of local marks with a zero
component. The real tests will also have $y\ne0$.

\subsection{The matrix pencil}

Let $H$ be the projective unitary group of
$B_0=\diag(1,1,-1)$ over $E/\Q$. Let $V$ be the eight-dimensional
rational space of trace-zero self-adjoint matrices with
$q(X)=-\Tr(X^2)/2$. Consider ordered independent pairs $X,Y$ in
$V$ satisfying $q(X)=q(Y)=\Tr(XY)=0$. For $c\in\Q^\times$ put
\begin{equation}\label{e:invs}
  F=c\det(zX+wY),\qquad
              -3x=-c^2\Tr(X^2Y^2),\qquad
                \gamma^3y=-c^3\det[X,Y].
\end{equation}
The three quantities $F,x,y$ are rational, since the commutator
is skew-adjoint. By the split calculation \cite[Lemma~9]{B},
with $-3x,\gamma^3y$ in place of the two commutator invariants,
\[
       \gamma^6 y^2=4(-3x)^3+c^2\disc F.
\]
For $\disc F\ne0$ each geometric fibre is an $H$-torsor.
Indeed after extending scalars to $E$ this is the split
calculation, and the action is defined over $\Q$.

We shall need an explicit representative in this fibre.
Index the coordinates by $\Z/3\Z$. Write
\[
 S e_j=e_{j+1},\qquad R e_j=e_{-j},\qquad P e_j=\zeta^j e_j,
 \qquad A_j=\zeta^j u-\zeta^{-j}v,\qquad D_A=\diag(A_0,A_1,A_2).
\]
Over an algebraic closure a representative is
\begin{equation}\label{e:T}
                  \mathcal X=(\ell S-\bar\ell S^{-1})D_A^{-1}.
\end{equation}
In fact $\sum A_j=0$ and $\prod A_j=cs$, which give respectively
$\Tr(\mathcal X^2)=0$ and $\det \mathcal X=F/c$. The commutator of the two
coefficients, multiplied by $-c$, has diagonal entries
\[
                 A_{j+1}-A_{j-1}=\gamma(\zeta^j u+\zeta^{-j}v).
\]
Its trace square and determinant give \eqref{e:invs}, using
$\Tr((XY)^2)=-2\Tr(X^2Y^2)$.

\subsection{A cochain from a change of basis}

Let $\sigma$ fix $E$ and write $\epsilon_\sigma=\chi_K(\sigma)$.
The Galois action on the two sets of linear forms gives cocycles
$a,b$ in the two copies of $\F_3(\chi_K)$, with the conventions
\[
 \sigma\ell=\zeta^{\epsilon_\sigma a_\sigma}
              \begin{cases}\ell&\epsilon_\sigma=1,\\
                           \bar\ell&\epsilon_\sigma=-1,\end{cases}
 \qquad
 \sigma u=\zeta^{\epsilon_\sigma b_\sigma}
              \begin{cases}u&\epsilon_\sigma=1,\\
                           v&\epsilon_\sigma=-1.\end{cases}
\]
The other two formulas have opposite exponents. These cocycles
represent the restrictions of the two classes. Put
\[
       \pi_\sigma(j)=\epsilon_\sigma j+b_\sigma,\qquad
       Q_\sigma=P^{-a_\sigma}S^{b_\sigma}R^{(1-\epsilon_\sigma)/2}.
\]
Then $\sigma A_j=\epsilon_\sigma A_{\pi_\sigma(j)}$ and
\begin{equation}\label{e:mon}
 \sigma \mathcal X=Q_\sigma^{-1}\mathcal X Q_\sigma,\qquad
 Q_\sigma Q_\tau
       =\zeta^{b_\sigma\epsilon_\sigma a_\tau}Q_{\sigma\tau}.
\end{equation}
These follow by applying both sides to the three coordinate vectors.

\begin{lemma}\label{l:localtorsor}
For any local data $b_v\in\mathcal B_v$, $a_v\in V_v(b)$
and mark as in \eqref{e:mark} with $cx\ne0$ the fibre of
\eqref{e:invs} has a point over $\Q_v$.
\end{lemma}
\begin{proof}
Over each factor of $E\otimes\Q_v$ the obstruction to descending
\eqref{e:T} in the split matrix algebra is, up to sign, the cup
product of $b_v$ and $a_v$. Indeed, the matrices
$\epsilon_\sigma Q_\sigma$ are determinant-one lifts and
\eqref{e:mon} gives the connecting map for
$\SL_3\to\PGL_3$. The product vanishes by \eqref{r:pairs}.

At a nonsplit place the resulting algebra with involution is
therefore a matrix algebra over the quadratic extension, with
adjoint involution for a Hermitian form. Here we use the usual
description of twists of the matrix algebra with unitary
involution, whose group of automorphisms fixing the center
pointwise is $H$. In dimension
three over a nonarchimedean local field all nonsingular
Hermitian forms are similar, since scaling can change the
determinant class. At the real place the form cannot be
definite, since a nonzero self-adjoint matrix with trace
square zero would then be impossible. It is therefore also
similar to $B_0$. This proves the assertion.
\end{proof}

\subsection{The character of the pencil}\label{s:phase}

Given a rational pencil $\mathbf x=(X,Y)$ in the fibre, choose $g$ with
\[
           zX+wY=g\mathcal X g^{-1},\qquad\det g=s .
\]
The scalar ambiguity is now $\mu_3$. By the triviality of the
projective stabilizer there is a cochain $t$ such that
\[
      g^{-1}\sigma g=\zeta^{-t_\sigma}Q_\sigma,\qquad
                            dt=b\cup a .
\]
Indeed the determinants agree, and the last identity follows
from \eqref{e:mon}. The construction is equally valid locally.
Let $\Omega$ be the three letters on which $\pi_\sigma$ acts. Define
$Z_{\mathbf x}$ and $\delta$ by
\begin{equation}\label{e:Z}
  Z_{\mathbf x,\sigma}(j)=t_\sigma+j a_\sigma,\qquad
          \delta_j=A_j/s,\qquad
                \prod_j\delta_j=c/s^2 .
\end{equation}
Then $Z_{\mathbf x}$ is a cocycle over $E$ with values in
$\kk^\Omega$, as follows from
$\pi_\sigma^{-1}(j)=\epsilon_\sigma(j-b_\sigma)$. To see that
$\delta\in C^\times$, define $b_\sigma$ for arbitrary $\sigma$
by the same formula for $\sigma u$, with $\epsilon_\sigma=\chi_K(\sigma)$.
Write $\sigma\zeta=\zeta^{\omega_\sigma}$. Then
$b_{\sigma\tau}=b_\sigma+\chi_d(\sigma)b_\tau$ and
$\sigma\delta_j=\delta_{\chi_d(\sigma)j+b_\sigma}$, since
$\chi_d(\sigma)=\omega_\sigma\epsilon_\sigma$. Thus $C$ corresponds
to $b$, whereas the algebra of the roots of $F$ corresponds to $a$.

We record the effect of the choices in this construction.
When $\ell,u$ are multiplied by $\zeta^i,\zeta^j$, respectively,
the new data are
\[
   a'=a+di,\quad b'=b+dj,\quad g'=gS^jP^{-i},\quad
                  t'=t+j a-b'\cup i .
\]
These identities follow by multiplication in \eqref{e:mon}.
The letters are relabeled by $l\mapsto l+j$, and the change
of $Z_{\mathbf x}$ after this relabeling is the coboundary of
the function $l\mapsto il$. Replacing $s$ by $-s$ interchanges
the conjugate forms, negates both cocycles and replaces $g$
by $gR$. This simply reverses the letters. Substitution of
variables of determinant one changes neither the cochains
nor $\delta$.

\subsection{Summing over the characters of the ground field}\label{r:prescribed}

Put
\[
   r_0=\frac{1}{|\Delta|m^2},\qquad
   q_*=r_0s^2=-\frac{3\,\sgn(d)}{16 f^2 m^2}.
\]
Thus $q_*$ is fixed. At $p\notin T$ choose a generator
$\alpha_p$ of the codifferent of $C_p$ with norm $r_0$,
using the surjectivity of the norm on units.
For $p\in T$ the quotient $\Nm\alpha_p/r_0$ is a unit on
the support of $W_p$.

For a given pair in \eqref{r:pairs} sum the character weights
over $\chi=\chi_0(\lambda\circ\Nm)$, as in
Section~\ref{r:classes}. The $\lambda$ in question are
parametrized by all cubic characters of
$\prod_{p\in T}\Z_p^\times$. Indeed the rational primes
determine the unramified values by the product formula, and
the sign has order two. Since $r_0$ is rational, orthogonality
restricts the integral at $T$ to
\begin{equation}\label{r:fixnorm}
               \Nm\alpha_p/r_0\in(\Z_p^\times)^3
                                     \qquad(p\in T),
\end{equation}
and multiplies it by the number $l_T$ of these characters.
For each $\alpha_p$ satisfying \eqref{r:fixnorm} we may divide
$\alpha_p$ by a scalar unit so that $\Nm\alpha_p=r_0$. Neither
the local weight nor $\chi_0$ changes under this operation,
since $\chi_0$ is trivial on scalar ideles. We make this
replacement only in the integrand and continue to integrate
over \eqref{r:fixnorm}, so there is no change of measure.
The result, denoted $\mathcal D(b,a)$, is independent of the choice of
$\chi_0$ and is bounded in absolute value by a constant depending
only on the fixed local data. The character sum in \eqref{r:sum} is
one sixth the sum of $\mathcal D(b,a)$ over the independent pairs.

The norm of $\alpha_p/\delta$ is now $q_*/c$ at every prime.
View $Z_{\mathbf x}$ as a cubic character of $C\otimes E$, using additive
notation and local reciprocity. It differs from the restriction
of $\chi_0$ by a scalar character of $E$ composed with the norm.
Indeed we can use the same representatives for $b,a$ in
\eqref{r:Z} as for the pencil, by changing the numbering of
the letters and adding coboundaries. The two constant terms then
have the same differential. It follows that
\begin{equation}\label{r:charpencil}
   \prod_p\chi_{0,p}(\alpha_p)=
         \zeta^{\sum_p\Psi_p(\mathbf x)},\qquad
   \Psi_p(\mathbf x)=\tfrac12\sum_{\lambda\mid p}
       \Psi_\lambda(\mathbf x),\qquad
   \Psi_\lambda(\mathbf x)=Z_{\mathbf x,\lambda}(\alpha_p/\delta).
\end{equation}
Here $\lambda$ runs over places of $E$ and the last evaluation
uses local reciprocity in additive notation.
To prove this, divide the argument on the left by the principal
idele $\delta$. Restriction to $E$ and evaluation on the
diagonally embedded ideles doubles the exponent, by compatibility
of reciprocity with norm. The scalar difference vanishes in
the sum since $q_*/c$ is a single rational number. This argument does not require the cochain
$t$ itself to descend from $E$ to $\Q$.

\subsection{The determinant character}

Write $[z]$ for the Kummer character of $z$ over $E_\lambda$,
using $\zeta$ to identify $\mu_3$ with $\F_3$, and
$\langle w,z\rangle_\lambda$ for its evaluation on $w$.
In the split matrix algebra over $E_\lambda$, for $h_\lambda\in\PGL_3(E_\lambda)$ we have
\begin{equation}\label{e:shift}
    \Psi_\lambda(h_\lambda\mathbf x h_\lambda^{-1})-
           \Psi_\lambda(\mathbf x)=
               \langle q_*/c,\det h_\lambda\rangle_\lambda .
\end{equation}
Indeed we multiply $h_\lambda g$ by $(\det h_\lambda)^{-1/3}$
to restore its determinant, so $t$ and every component of
$Z_{\mathbf x}$ change by $[\det h_\lambda]$. The determinant
of any linear representative may be used. Hence the change of
the exponent in \eqref{r:charpencil} under $h\in H(\Adel)$ is
\begin{equation}\label{e:char}
 \xi_c(h)=\tfrac12\sum_{p}\sum_{\lambda\mid p}
      \langle q_*/c,\det h_\lambda\rangle_\lambda .
\end{equation}
This additive character is trivial on $H(\Q)$ by reciprocity
and on $H(\R)$. At a split prime of $E$ the determinants on the
two factors are inverse modulo cubes by the adjoint relation,
and the identifications by $\zeta$ also have opposite signs.
Thus the two terms are equal. In particular if $p\notin T$ splits
and $v_p(c)=1$, this character is onto on $H(\Q_p)$ by the tame
Hilbert symbol, since $q_*$ is a unit and the determinant modulo
cubes on $\PGL_3(\Q_p)$ is surjective.

We may also evaluate the terms in \eqref{r:charpencil} on
local pencils. For $p\notin T$ the result is independent of the
choice of generator of the codifferent of norm $r_0$. Indeed,
by Section~\ref{r:classes}, $Z_{\mathbf x,\lambda}$ differs
from an unramified character by a norm character, and the
quotient of two such generators is a norm-one unit. At $p\in T$ integrate
$\zeta^{\Psi_p}$ against $W_p(\alpha_p)\,d^\times\alpha_p$
as in \eqref{r:fixnorm}. The choice of scalar adjustment there
is immaterial since $Z_{\mathbf x}$ has trace zero.
An identification with the given algebra $C_p$ may be chosen
arbitrarily, since the weight and measure are invariant under
its automorphisms. These functions of the local pencil are
locally constant. Indeed on sufficiently small neighborhoods
we may choose the factorizations, roots and changes of basis
continuously over a fixed finite extension. This fixes the
finite-valued cocycles. The scalar adjustment can also be
chosen continuously there, and the integrals are over compact
sets with fixed measure in local algebra coordinates.

\section{Integral lattices and the local character}\label{s:graph}

We now determine the value of the local character on integral
pencils at a prime $p>3$ outside $T$. Let $v_p(c)=0$ or $1$,
and suppose first that $v_p(d)\in\{0,1\}$. Over each factor
$E_\lambda$ we choose a lattice in the three-dimensional
space up to homothety. If $c$ is a unit, we require both
matrices to preserve this lattice. For $p\mid c$
we choose also a projective row modulo $p$ and, in coordinates
making it the first row, a graph of the form
\begin{equation}\label{e:graph}
   \begin{pmatrix}a&\mathbf r\\ c^{-1}\mathbf v&W\end{pmatrix},
   \qquad \mathbf v\equiv \kappa J_0 \mathbf r^t\bmod p,\qquad
         J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\end{equation}
All four blocks before the division by $c$ are integral and
$\kappa$ is a unit modulo $p$. In a fixed coordinate lattice
the graph for a row $l^t$ is the image of the integral
trace-zero matrices under
\[
       Z\longmapsto Z+(\kappa/c)(l\times(Z^t l))l^t .
\]
Here the order of the cross product is reversed from that in
Section~\ref{s:analytic}, so as to give the sign in \eqref{e:graph}.
Conjugation by an integral change of basis $h_1$ replaces
$l$ by $h_1^{-t}l$ and multiplies $\kappa$ by $\det h_1$. Rescaling the row changes the parameter by an
inverse cube. In particular in the given lattice coordinates
$[\kappa]$ is unambiguous, interpreting a residue unit by any
unit lift.

\subsection{The split matrix calculation}

We recall the precise consequence of the integral calculation
of \cite[Proposition~10]{B}. In the split matrix problem over
$E_\lambda$, a pair in one of the lattices has $F$ integral.
If $\disc F$ is locally fundamental, then $[\beta]$ is a unit
class and $(\beta)$ is the cube of a primitive integral ideal.
Conversely for these data there is exactly one choice of lattice
up to homothety, including the row and graph when present, for
a fixed rational pair. Indeed, in the notation of that proposition
the mark is $\gamma^3\beta$, since $\sqrt{\disc F}=\gamma^3s$.
The argument there works unchanged over the unramified extension
$E_\lambda/\Q_p$. It uses the maximal order of $F$, and integral
diagonal conjugation in its splitting algebra. In the unramified
case, if the column and row pencils have rank one, the graph
condition gives them the same parameter kernel. Their common
linear factor would give a multiple root of the cubic modulo $p$.
In the ramified case its algebra is the
product of the ground field with a ramified quadratic field and
the trace dual is used on the latter. Uniqueness of the integral
orbit is uniqueness of the lattice data because the ordered pair
has trivial projective stabilizer. Both the ideal test and
primitivity descend under unramified extension.

For integral $F$ of locally fundamental discriminant the class
$a$ is unramified, as is seen from the local root algebra.
Conversely, for such a class there is an integral model in
\eqref{e:F}. Take an integral basis of the local quadratic order,
a unit representative, and adjust the determinant by a unit.
It is the unique model up to integral substitution in a given
rational $\SL_2$-orbit. Indeed a nonintegral elementary divisor
$\diag(p^{-l},p^l)$, $l>0$, taking an integral cubic to an
integral one would require its first two coefficients to be
divisible by $p^3,p$, respectively, contrary to local
fundamentality.

\begin{lemma}\label{l:kappa}
In the lattice coordinates of \eqref{e:graph} the invariant
$\Psi_\lambda$ is
\[
       0\quad(p\nmid c),\qquad
       \langle q_*/c,\kappa\rangle_\lambda\quad(p\mid c).
\]
\end{lemma}
\begin{proof}
Suppose first $d$ is a unit. All cube roots in \eqref{e:T}
can be chosen over the maximal unramified extension, using
the integral model above and the primitive ideal condition.
When $c$ is a unit all $A_j$ are units. Otherwise exactly one
of them is a nonunit, say $A_0$, and then $u,v$ are units.
In these coordinates the graph is given by the first row,
since
\[
     \mathbf r=(-\bar\ell/A_1,\ell/A_2),\qquad
     \mathbf v=(c/A_0)(\ell,-\bar\ell)^t .
\]
Its parameter is $-c A_2/A_0\equiv-A_1^3/s\bmod p$.
Since $Q_\sigma=1$ on inertia, the projective matrix
of $g$ is defined over an unramified extension. By lattice
uniqueness over that extension we may take an integral
unimodular representative. Its determinant normalization requires
only the cube root of a unit. Thus $t$ is unramified.
If $p\nmid c$, all $\delta_j$ and all components of $\alpha_p$
are units. Hence $\Psi_\lambda=0$.

If $p\mid c$, the unique exceptional letter $0$ is fixed,
so $b=0$ with this numbering. Only $\delta_0$ has nonzero
valuation, equal to one, and $Z_{\mathbf x}(0)=t$. Write
$e_0^tg^{-1}=\lambda_1 l^t$ with $l^t$ a primitive row
over the base field. This is possible since
$\sigma\lambda_1/\lambda_1=\zeta^{t_\sigma}$ by
\eqref{e:mon} and the formula for $g$. Here $\lambda_1$
is a unit. The parameter in the base coordinates is
$-A_1^3\lambda_1^3$ modulo $p$. The residue of $A_1$ is
rational over the base, since even when $\chi_K(\sigma)=-1$
we have $\sigma A_1=-A_2\equiv A_1$. Thus $[\kappa]=t$ and
the answer follows since $\delta_0^{-1}$ has the same valuation
$-1$ as $q_*/c$.

Suppose now $v_p(d)=1$. We may take $b=a=0$ locally as cocycles,
so $Z_{\mathbf x}$ is scalar and $\Psi_\lambda$ is the value of
$t$ at $q_*/c$. Write $\rho=s^2$ and
\[
  u=A+sB,\quad v=A-sB,\qquad \ell=L+sM,\quad\bar\ell=L-sM ,
               \qquad U_0=3A^2+\rho B^2,\quad c=2B U_0.
\]
Here $A,B$ are integral and primitive, and $L,M$ are integral
linear forms. With $e_\pm=e_1\pm e_2$ take the columns of
$C_0$ to be $e_-/s,e_0,e_+$. Then $\det C_0=-2/s$.
Direct substitution gives $C_0^{-1}\mathcal X C_0$ equal to
\[
 \begin{pmatrix}
 (\gamma LA+M\rho B)/U_0&L/(2B)&\rho(\gamma MA+LB)/U_0\\
 2(LB-\gamma MA)/U_0&0&2(\gamma LA-M\rho B)/U_0\\
 -(\gamma MA+LB)/U_0&M/(2B)&-(\gamma LA+M\rho B)/U_0
 \end{pmatrix}.
\]
This is integral for $c$ a unit. If $p\mid A$, the first
column gives the graph with $\kappa=-4B^3\bmod p$.
If $p\mid B$, cyclically reorder the basis starting with $e_0$.
The first column now gives $\kappa=(\gamma A)^3/2\bmod p$.
In both cases $[\kappa]=[-1/2]$.
Since $C_0^{-1}$ gives the required descent before determinant
normalization, the cochain $t$ is $[\det(C_0^{-1})/s]=[-1/2]$.
This proves the lemma in the displayed bases. It follows in
every integral basis by \eqref{e:shift} and the transformation of
$\kappa$, using uniqueness of the lattice data.
\end{proof}

\subsection{Descent to the unitary group}

At a split prime use one factor of $E_p=E\otimes\Q_p$ to
specify the lattice and graph. The other is determined by
self-adjointness. In particular, in the coordinates
\eqref{e:graph}, transposition followed by conjugation by
$\diag(c,1,1)$ takes the graph to the graph of parameter
$-\kappa^{-1}$. At an inert prime impose the adjoint-stable
condition on the lattice of matrices over $E_p$ and take
its self-adjoint part. We record the details.

\begin{lemma}\label{l:fiber}
For $p>3$ the lattice data just described form one
$H(\Q_p)$-orbit at each level $v_p(c)=0,1$.
Let $K'_p$ be the stabilizer of one choice, and let $v_p^H$ be
the volume of the standard hyperspecial subgroup. Then
\[
  \vol K'_p=
  \begin{cases}
    v_p^H &p\nmid c,\\
    v_p^H/(p^3-1)&p\mid c,\ p\equiv1\bmod3,\\
    v_p^H/(p^3+1)&p\mid c,\ p\equiv2\bmod3 .
  \end{cases}
\]
For a fixed pair with admissible invariants as above, including
integrality of $F$, the set of elements of $H(\Q_p)$ taking it
into the chosen lattice is a
single coset of $K'_p$. On pairs there the sum $\Psi_p$
depends only on $c$ and the lattice data, and is zero for
the standard lattice when $p\nmid c$.
\end{lemma}
\begin{proof}
For split $p$ these assertions follow from the split calculation,
the transitivity of $\GL_3(\Z_p)$ on the graphs and their number
$(p^2+p+1)(p-1)$. To apply Lemma~\ref{l:kappa} to the second
factor, use the transpose operation just described and
\eqref{e:shift} for the fixed change of basis. In particular
there is no dependence on the pair in either factor.

For inert $p$ the involution on the split problem over $E_p$
preserves the unique data belonging to a self-adjoint pair.
At level zero the underlying lattice is self-dual up to
homothety. At level one let $T_0$ be that lattice and $T_1$
the inverse image in it of the kernel of the projective row.
In a row basis the transpose operation above replaces $T_0$
by the dual of $T_1$ up to homothety. Thus $T_0^\#$ is
homothetic to $T_1$. Scaling the form we have Gram matrix
$\diag(1,pJ)$ on $T_0$, with $J$ unimodular Hermitian,
and the row is given by the radical plane modulo $p$.
Conversely in this basis put $\theta=(p/c)\kappa$.
The graph in denominator $p$ is adjoint-stable precisely when
$\theta\bar\theta=-1/\det J$, by substituting the adjoint
in \eqref{e:graph}. There are $p+1$ such parameters. The
self-adjoint part generates the graph over $\OO_{E_p}$ by
unramified descent. Using a hyperbolic basis for $J$, diagonal
unitaries in its two-space have all norm-one determinants and
so act transitively on these parameters.

By the classification of Hermitian forms, $H(\Q_p)$ acts
transitively on the homothety classes of lattices of each type.
To compare the volumes, scale a level-one lattice to have elementary
divisors $(0,1,1)$ for the fixed form. It has $p+1$ self-dual
overlattices, the isotropic lines of $T_0^\#/T_0$.
A self-dual lattice has $p^3+1$ such neighbors, given by the
orthogonal planes of the isotropic lines of its reduction.
These finite Hermitian counts follow by diagonalization and
the norm map, and the respective stabilizers act transitively
by lifting hyperbolic bases. The ratio of stabilizer volumes
is therefore $(p+1)/(p^3+1)$. Dividing by $p+1$ gives the
formula. Uniqueness of the data gives the coset assertion,
and Lemma~\ref{l:kappa} in any fixed adapted basis, with
\eqref{e:shift}, gives the assertion about $\Psi_p$.

Finally $K'_p$ is also the full stabilizer in $H(\Q_p)$ of
the resulting lattice in $V$. Indeed the lattice contains a
pair with locally fundamental discriminant. For example choose
a unit $d$, both local classes trivial, and
$u=A+sB$ with $A$ a unit. If $p\mid c$ choose $B$ of valuation
one, and otherwise choose a primitive $u$ with unit marked
value. This constructs the desired level, since the family of
graphs depends only on the valuation of $c$ and replacing $c$
by a unit multiple scales the discriminant by a unit.
Apply local existence and transitivity, and then use uniqueness
of the data for this pair.
\end{proof}

\section{The weights and their integrals}\label{s:measure}

We choose weights on pairs of matrices so that the product of the
local integrals, after integration over $c$, is $P_bP_a$ as in
Lemma~\ref{r:total}. At each place one factor $1/m_v^0$ comes from
a stabilizer and a second from the multiplicity of the map taking
a mark to its invariants.

Write $\mathscr J=H\times\SL_2$, acting by
conjugation and by determinant-one substitution, with the latter
viewed as a left action using inverses. We use measures from
rational invariant differentials. At almost all primes the
standard compact subgroups have the measures obtained by
dividing their point counts over $\F_p$ by $p^{\dim}$.
Let
\[
        d\mu=\left|\frac{dX\,dY}
                     {dq(X)\,d\Tr(XY)\,dq(Y)}\right|
\]
on independent totally isotropic pairs, with a rational volume
form on $V$. We use $d=16\disc F/81$ as the discriminant
coordinate of a pair, also when summing before the squarefree
condition.

\subsection{Disintegration}

Let $d\lambda_v$ be the usual additive measure in the coordinate
$d$, giving $\Z_p$ volume one at a finite place. At fixed $c$,
on the locus under consideration, the local integral of a test
$\Phi$ for $d\mu$ is
\begin{equation}\label{e:dis}
 |C_*|_v |c|_v^{-3}
 \int d\lambda_v\,\sum_{a}\sum_{y}
       \frac{dx}{|y|_v}\frac{1}{m_v^0}
             \int_{\mathscr J(\Q_v)}\Phi(j\cdot(X,Y))\,dj .
\end{equation}
Here we integrate over $d$ and $x$ and sum over the solutions
$y$ of \eqref{e:mark} and the local rational binary orbits with
nonempty fibre. The constant $C_*\ne0$ is rational and independent
of the place. At $y=0$ we use the regular residue differential.

Indeed, over $E$ the torsor calculation
\cite[Lemma~11]{B} gives the differential $c^{-3}dH\,dF\,dx/y$
up to a constant, after the replacements in \eqref{e:invs}.
The binary differential $dF$ is a constant times the product of
$d\SL_2$ and the differential of $d$, as one sees by differentiating on diagonal
cubics. The ratio of these invariant algebraic differentials
is rational since both are defined over $\Q$.
The stabilizer of the pair in $\mathscr J$ projects isomorphically
to the binary stabilizer, by the torsor property. Its local
order gives the divisor $m_v^0$ in \eqref{e:dis}. We omit
the factors $|C_*|_v$ in what follows, since their product is one.

\subsection{The mark at infinity}

Let $N$ tend to infinity and take a smooth weight
$0\le W\le1$ on $d/N^4$, supported on a compact subinterval
of the chosen open half-line. On $K_\R=\R^2$ or $\C$ use
ordinary area $dw$ and put $\kappa_\infty=1$ or $1/2$,
respectively. The embedding covolume of $\OO_K$ is
$\kappa_\infty\sqrt{|D|}$. For $w=\beta_0^{1/3}z_0$ the
covolume of $\beta_0^{1/3}J^{-1}$ is therefore
$\kappa_\infty A\sqrt{|D|}$. Use real cube roots on $\R^2$
and conjugate roots at a complex place.

Choose a nonnegative smooth compactly supported function $\varphi$ of integral one
on this plane, invariant under the norm-one cube roots of
unity, supported away from
\[
             \Nm w=0,\qquad w^3-\bar w^3=0,\qquad
                                      w^3+\bar w^3=0 .
\]
We may take it invariant also under negation and conjugation.
For fixed $R_0\ge1$ we choose the real weight so that the
innermost integral in \eqref{e:dis} equals
\begin{equation}\label{e:markreal}
   W(d/N^4)\frac{\kappa_\infty\zeta(2)}{R_0^2}
       \varphi\left(\frac{w}{R_0|D|^{1/4}}\right),
                       \qquad D=s^2/\eta^2 .
\end{equation}
Here $\zeta(2)$ denotes the Riemann zeta value. The expression
is a function of $d,c,x,y$. Its support has $|c|\asymp N$,
$|x|\asymp N^2$, $|y|\asymp N^3$, with constants depending on
the fixed real tests. It is realized by a smooth compactly
supported test on the ordered pairs, depending smoothly on
$c/N$ in a compact set away from zero. Indeed for the original
pair the invariants calculated with level one are $F/c,x/c^2,
y/c^3$. The support in the resulting quotient is compact.
Use finitely many local sections of the orbit map, multiplying
a partition of unity on the base by nonnegative smooth functions
in the group direction normalized to give orbital integral one.
The finite stabilizer is included in that normalization.

\subsection{The finite places}

Fix $L>\max T$, large enough to include all exceptional primes
for the fixed differentials and integral models. At
$p\le L$ impose the specified conditions on $d$, including
$v_p(d)\le1$ outside $T$. Take $a_p\in V_p(b)$ and $b_p\in\mathcal B_p$.
For $p\in T$ require $z_0$ to generate $J_p^{-1}$ and
$v_p(c)$ to be bounded above by a sufficiently large fixed
constant. Denote the fraction of primitive vectors satisfying
these conditions by $\delta_p(b)$, using additive Haar measure.
This is positive for a sufficiently large bound, since on
generators the polynomial for $c$ is not identically zero.
It is locally constant in the local data. We prescribe the
orbital integral
\begin{equation}\label{e:markfinite}
             A_p/\delta_p(b),\qquad A_p=p^{v_p(A)}
\end{equation}
on this set and zero otherwise. The test depends only on the
invariants and binary orbit in the quotient, since changing
a representative gives a bijection of the local lattices and
the kernel of $z_0\mapsto(\beta,x)$ acts by units. One may
choose local representatives with valuations in $[0,2]$ so
that $J_p$ is the unit ideal.

At $p\le L$ outside $T$ require the primitive mark
condition and give the orbital integral value one. For compactness
also require $v_p(c),v_p(x)\le L$ there. The latter cutoffs
will disappear as $L$ tends to infinity. These finite-place
orbital integrals are realized by nonnegative locally constant
compactly supported tests, just as at infinity, using local
sections and compact open sets. The variables $c$ and $x$
are bounded away from zero on each support, and the same is
true of the discriminant. For fixed $L$ only finitely many
tests occur as $c$ varies. We can subdivide each further by
the values of $\zeta^{\Psi_p}$, integrated at $T$, by local
constancy. The prescribed orbital integral refers to the sum
of these pieces.

At $p>L$ restrict $c$ to $v_p(c)=0,1$. Use the standard
lattice or one graph lattice $\Lambda_p$ of Section~\ref{s:graph},
respectively. Our test is
\begin{equation}\label{e:large}
       \frac{\ind_{X,Y\in\Lambda_p,\ X\wedge Y\ {\rm primitive}}}
              {\vol K'_p\,\vol\SL_2(\Z_p)} .
\end{equation}
Here primitive means that the pair spans a saturated submodule
of $\Lambda_p$. If $v_p(d)=0,1$, the orbital integral is one
for precisely the admissible data with primitive mark, and zero
otherwise. Indeed the set of binary substitutions giving an
integral cubic is one integral coset, and the conjugation
volume is given by Lemma~\ref{l:fiber}. Primitivity follows
since division of one vector by $p$ after an integral basis
change would divide the discriminant by $p^6$. Before the
sieve we allow $p^2\mid d$ at these primes.

\subsection{The product}

We now compute the product of the local integrals, imposing
the squarefree conditions also at $p>L$. We multiply
\eqref{e:dis} by $|c|_v^3$ and integrate over $c$. The contribution of the binary orbits is $|V_v(b)|/m_v^0$
at every place, by Lemma~\ref{l:localtorsor}. For the marked
class the change of variables for fixed $d$ is
\begin{equation}\label{e:residue}
 \frac{dc\,dx}{|y|_v}
  =|\eta|_v^{-1}
       \left|\frac{d\beta\,dx}{d(\Nm\beta-x^3)}\right|_v .
\end{equation}
At finite places $d\beta$ uses an integral basis of $K_p$,
since the second coordinate of $\beta$ is $\eta c$.
The factors of two cancel even at $2$. At infinity $d\beta$
is ordinary embedding area in $\beta$ divided by
$\kappa_\infty\sqrt{|D|}$.

Under $\beta=\beta_0 z_0^3$, $x=x_0\Nm z_0$, with
$x_0^3=\Nm\beta_0$, the last residue measure pulls back to
$|3x_0|_v\,dz_0$, where $dz_0$ has the same normalization as
$d\beta$. Indeed $z_0\mapsto\beta_0z_0^3$ has Jacobian
$|9x_0^3(\Nm z_0)^2|_v$, which we divide by $|3x^2|_v$.
The map to $(\beta,x)$ has multiplicity $m_v^0$, since the
norm-one cube roots of unity form $M$.
All points in the given class arise, as the norm of a chosen
cube root may be adjusted by a rational cube root of unity,
using that squaring is bijective on $\mu_3(\Q_v)$.

Thus, omitting for the moment the extra cutoffs at
$p\notin T$, the marked contribution at $p$ is
\[
        |\eta|_p^{-1}|3|_p(1-p^{-2})\,|\mathcal B_p|/m_p^0 .
\]
In fact for representatives as above $|x_0|_p=A_p^{-1}$,
so \eqref{e:markfinite} cancels the two extra factors.
At infinity use the variable $w$ in \eqref{e:markreal}.
After integration the marked contribution with $W$ removed is
\[
           |\eta|_\infty^{-1}\,3\zeta(2)/m_\infty^0 .
\]
Here $|\mathcal B_\infty|=1$. Combining the two calculations
and using the product formula gives
\[
    \prod_v\frac{|V_v(b)|}{m_v^0}
    \prod_v\frac{|\mathcal B_v|}{m_v^0}=P_aP_b.
\]
The remaining integration in the discriminant coordinate
uses the ordinary local densities of our family.

The extra restrictions at $p\notin T$ have total
cost $o(1)$ in this product as $L\to\infty$. In fact for a
primitive vector the form giving $c$ is an integral cubic
of locally fundamental discriminant up to a unit, by the
basis construction in \eqref{e:F}. A multiple root modulo
$p$ cannot lift modulo $p^2$, since the discriminant would
then be divisible by $p^2$. There are at most three projective
roots modulo $p^j$ for $j\ge2$. Thus $p^2\mid c$ has probability
$O(p^{-2})$, uniformly in the admissible data. The norm
$\Nm$ on primitive vectors is a unit in the inert case, has
valuation at most one in the ramified case, and is a product of
two coordinates in the split case. The extra bounds on $v_p(x)$
and $v_p(c)$ therefore disappear by summability.

\section{Equidistribution}\label{s:emv}

To estimate the sum of $\Re\mathcal D(b,a)$, we consider the two
weights $B_*\pm\Re\mathcal D(b,a)$ with $B_*$ large enough to
make both nonnegative. Restricting to compact sets gives lower
bounds for both sums. We shall see that the two main terms agree
by averaging the determinant character over the unitary group.
Throughout this section the real weights and their scale $R_0$
are fixed.

Take a fixed finite set $\mathcal P$ of primes congruent to
one modulo three outside $T$, all at most $L$.
We require a prime of $\mathcal P$ at which $d$ is a nonsquare
unit and two primes of $\mathcal P$ at which $d$ is a square
unit and the local classes satisfy, respectively,
\[
                  b=0,\ a\ne0,\qquad a=0,\ b\ne0 .
\]
These tests ensure that both exceptional square classes have
been excluded, $F$ is irreducible with nonsquare discriminant
and the global classes are independent. They apply also before
the sieve. In the product integral of Section~\ref{s:measure}
their relative cost tends to zero as $\mathcal P$ increases.
Indeed on square units the unramified group at such a prime
has order three and the two classes are independent and uniform
in the local measure. Thus each desired event has probability
bounded below, independently of the prime. One may first drop
the extra mark cutoffs in estimating the cost.

\subsection{The adelic sum}

We use Tamagawa measures and write $[J]=J(\Adel)/J(\Q)$ for
each of our groups. Let $\Phi_{c,N}$ be the product of the tests
of Section~\ref{s:measure}, where we allow a finite sum of
products to impose the preceding conditions. For $p>L$ let
$\lambda_p(c)$ be the value of $\Psi_p$ on an admissible pair
in the chosen lattice with locally fundamental discriminant.
By Lemma~\ref{l:fiber} this is well defined and is zero if
$p\nmid c$. Set $j=(h,g_2)$ and put
\[
  \mathscr Z_c(j,\mathbf x)
     =l_T\int\zeta^{\,\sum_{p\le L}\Psi_p(j_p\mathbf x)
                        +\sum_{p>L}\lambda_p(c)-\xi_c(h)}
          \prod_{p\in T}W_p(\alpha_p)\,d^\times\alpha_p ,
\]
integrating with the restriction and scalar adjustment in
\eqref{r:fixnorm}. At $p\le L$ the local formulas use $d=16\disc F/81$
and $r_0=q_*/s^2$. Thus they apply even if $d$ fails to be
fundamental at a prime greater than $L$. The exponent at $p>L$
is defined by the lattice constants even on pairs to be removed
by the sieve.

Put $B_*=l_T\prod_{p\in T}\|W_p\|_1$. For each choice of sign,
we consider the nonnegative integral
\begin{equation}\label{e:theta}
 \mathscr N_\pm(N,L)=
 \sum_c\int_{[H]\times[\SL_2]}
   \sum_{\mathbf x=(X,Y)}
      \Phi_{c,N}(j\mathbf x)
       \big(B_*\pm\Re\mathscr Z_c(j,\mathbf x)\big)\,dj .
\end{equation}
Here $j=(h,g_2)$, the inner sum is over rational independent
totally isotropic pairs, and $c\in\Q^\times$ with
$v_p(c)=0,1$ for $p>L$. The bounds at the remaining primes
give a fixed common denominator for $c$. The character
$\xi_c$ is trivial on rational elements, so the integral is
well defined.

For points satisfying $v_p(d)\le1$ at all $p>L$ we have
$\mathscr Z_c(j,\mathbf x)=\mathcal D(b,a)$ by
\eqref{r:charpencil} and \eqref{e:shift}. In particular the
weight is independent of the mark. Unfolding these points gives
at most the sum over such $d,b,a$ of $B_*\pm\Re\mathcal D(b,a)$
times the mark weights \eqref{e:markreal} and
\eqref{e:markfinite}, with primitive marks. Indeed the global
stabilizer is trivial, and there is at most one rational orbit
per choice of $d,b,a,\beta,x$. This follows first by the binary
orbit description, then by the torsor property. For a global
$\beta$ with the indicated local ideal conditions, $\beta/\beta_0$
is a cube by the definition of its global class, and its root
belongs to $J^{-1}$ and is primitive at every prime. The local
orbital integrals are precisely the prescribed weights, possibly
with additional restrictions. This upper comparison requires
only injectivity of the map to the marked data.

Write $D_{\rm fam}$ for the ordinary density of the chosen
family on the specified half-line, so the weighted count of
its $d$ is asymptotic to $D_{\rm fam} N^4\int W(t)\,dt$.
In particular this density includes the squarefree condition
away from $T$. We shall prove that
\begin{equation}\label{e:thetalower}
 \liminf_{N\to\infty}\frac{\mathscr N_\pm(N,L)}{N^4}
   \ \ge\
 B_* P_aP_b D_{\rm fam}\int W(t)\,dt-o_{L,\mathcal P}(1),
\end{equation}
where the last term tends to zero on first increasing $L$ for
fixed $\mathcal P$ and then increasing $\mathcal P$.

\subsection{The closed unitary orbits}\label{s:unitaryvol}

Put $G=\operatorname{Spin}(q)$ and let $\widetilde H$ be the
special unitary group covering $H$. The conjugation action of
$H$ on $V$ lifts to $G$. Indeed, the lift for $\widetilde H$
kills the central kernel of order three since the spin covering
has degree two. The space $V$ is split over $\Q$. In the
diagonal model the trace-zero diagonal part has form
$-(a^2+ab+b^2)$, the negative of a norm from $E$. The three
off-diagonal pairs give one negative and two positive copies
of the same norm form.

We also verify that $\tau(H)=1$. In the notation of
\cite[(4.2.2), (5.1.1)]{Ko}, the center of the complex dual
group is cyclic of order three, with complex conjugation
acting by inversion. It has trivial invariants and trivial
local-global kernel in degree one. Indeed restriction to $E$
is injective by corestriction, and a character of $E$ trivial
everywhere locally is trivial by Chebotarev. The identity
follows from the cited formulas and the Tamagawa number theorem
for simply connected groups \cite{Ta}.

Write $\mathbb A_f$ for the finite adeles. Fix a compact open
level $U=\prod_p U_p$ in $G(\mathbb A_f)$, equal at $p>L$
to the stabilizer of the standard lattice in $V(\Q_p)$.
At these primes suppose $v_p(c)\in\{0,1\}$. There is
$m_c\in G(\mathbb A_f)$, equal to the identity except at
$p>L$ dividing $c$, taking the chosen graph lattices to
the standard lattices. At a split prime we use the standard
underlying lattice and the inverse unipotent shear of
\cite[\S\S3.1, 4.2 and 6.1]{B}.

Suppose next that the prime is inert. We choose a basis
$e_0,f,g$ of the underlying Hermitian lattice with Gram matrix
$\diag(1,pJ)$, where $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
This choice is possible by the classification of unimodular
Hermitian forms over an unramified extension. The basis
$e_0,f,g/p$ spans a self-dual lattice, which we may identify
with the standard one by an element of $H(\Q_p)$. In the first
basis the lower two-by-two block of a self-adjoint matrix is
$\left(\begin{smallmatrix}x&y\\z&\bar x\end{smallmatrix}\right)$
with $y,z\in\Q_p$. Its top row to the right of the diagonal is
$(r_f,r_g)$ and its first column below the diagonal is
$p^{-1}(\bar r_g,\bar r_f)^t$. The graph condition requires
$r_f,r_g$ modulo $p$ to lie on two lines defined by
$\bar r_f=\theta r_f$ and $\bar r_g=-\theta r_g$,
respectively. These lines are orthogonal under
$(u,v)\mapsto\Tr_{E_p/\Q_p}(u\bar v)$.
In the self-dual basis the coordinates become
$(y/p,pz)$ and $(r_f,r_g/p)$. The first change scales
one hyperbolic pair by $p^{-1},p$. The second scales one
more such pair by $p^{-1},p$, leaving the other pair unchanged,
as is seen by lifting dual bases adapted to the two lines.
Thus the isometry carrying the standard lattice to the graph
lattice has spinor norm $p^2$ modulo squares and lifts to $G$.

\begin{lemma}\label{l:unitaryvol}
For every $h_f\in H(\mathbb A_f)$ the $H(\R)$-orbit through
$m_c h_f$ in
$U\backslash G(\mathbb A)/G(\Q)$ is closed. Its volume is
\[
       \gg_U \prod_{\substack{p>L\\p\mid c}}
                          \frac{p^3-1}{3}.
\]
Consequently, as the product of these primes tends to infinity,
the orbit probability measures converge to Haar probability,
uniformly in $h_f$ and in the graphs, on every fixed smooth
compactly supported test.
\end{lemma}
\begin{proof}
Strong approximation for $G$ identifies the quotient with
a single real congruence quotient. After this identification
the orbit passes through a rational point and is closed by
arithmeticity. Its stabilizer in $H(\R)$ is
\[
     \Gamma=H(\Q)\cap h_f^{-1}
       \big(H(\mathbb A_f)\cap m_c^{-1}U m_c\big)h_f .
\]
Indeed the real component of a rational element of $G$ lies
in $H$ only if the element belongs to $H(\Q)$.

The intersection of $\Gamma$ with the image of
$\widetilde H(\Q)$ has bounded index, uniformly in $c$ and
$h_f$. To see this, take the determinant of a projective
representative over $E$ modulo cubes. This is well defined
and has kernel the image of $\widetilde H(\Q)$, since a
Hermitian similitude of determinant one has multiplier one.
At every $p>L$ the determinant has valuations divisible by
three, since the local stabilizer before conjugation preserves
a lattice up to homothety and the determinant class is unchanged
by conjugation. The subgroup of $E^\times/E^{\times3}$ with
these valuation restrictions is finite by the unit theorem
and finiteness of the ideal class group.

Pull the finite stabilizer back to $\widetilde H(\mathbb A_f)$.
Conjugation by $h_f$ preserves the local Haar measures, as
it acts on the Lie algebra with determinant one. At $p>L$
not dividing $c$ the inverse image is hyperspecial. At a
graph prime its volume relative to the hyperspecial volume
is at most $3/(p^3-1)$. Indeed the stabilizer in $H$ has
relative volume $1/(p^3-1)$ or $1/(p^3+1)$ as computed above.
In passing to the covering group the ratio increases by at
most the index of the determinant-one image in the ordinary
hyperspecial subgroup. This index is at most three by the
unit determinant classes modulo cubes. At split primes we use
the projection to one factor and the cover $\SL_3\to\PGL_3$.
The local factors at $p\le L$ are fixed.
Strong approximation for $\widetilde H$ now gives the stated
lower bound, since the real covolume for the lifted arithmetic
group is inversely proportional to the volume of its finite
level. Passing to $H(\R)$ changes this bound by at most a
fixed factor by the index estimate and the finite central kernel.

Finally $H(\R)$ is connected and semisimple without compact
factors. It has finite centralizer and is maximal connected
in $G(\R)$. These last assertions can be checked over $\C$,
where the inclusion is precisely the adjoint inclusion
$\PGL_3\subset\operatorname{Spin}_8$ treated in
\cite[\S6]{B}. Indeed the complement of $\mathfrak{sl}_3$
in $\mathfrak{so}_8$ is the sum of the two dual irreducible
modules of dimension ten. The bracket of either summand with
itself has nonzero projection on the other. Thus there are no
fixed vectors or proper intermediate Lie algebras.
Any proper intermediate subgroup is therefore
a finite extension of $H(\R)$ in its normalizer. Its orbit
volume is bounded below by a fixed multiple of the $H(\R)$-orbit
volume. Taking the volume parameter in \cite[Theorem~1.3]{EMV}
to be the square root of this latter volume leaves only the
whole group, which proves the convergence.
\end{proof}

\subsection{A lower bound on the compact part}

For fixed $L$ we require that $c$ have a split prime divisor
greater than $L$, so that $\xi_c$ is surjective.
After clearing the fixed denominators, the excluded integers
have density zero. Indeed, we may first omit all multiples of
any finite set of such primes and then use the divergence of
the sum of their reciprocals. We shall see below that the
excluded levels contribute negligibly to the main term. Also $\prod_{p>L,\ p\mid c}p\gg_L |c|$, since
the valuations at the other primes are bounded.

At the large primes transport the graph lattices by $m_c$
to the standard lattices. Set aside the scalar
\[
          D_c=\prod_{p>L}(\vol K'_p\,\vol\SL_2(\Z_p))^{-1}
                      \ll_L |c|^3
\]
from \eqref{e:large}. The estimate follows from
Lemma~\ref{l:fiber} and the factors $1+O(p^{-2})$
for the standard compact volumes. The remaining test at
$p>L$ is the standard primitive condition. At $p\le L$
subdivide the tests so that the local factors of $\mathscr Z_c$
are fixed. There are only finitely many such tests, invariant
under a common compact open level $U$ of $G$ as above.
On each piece the weight is $B_*\pm\Re(z\zeta^{-\xi_c(h)})$
with $|z|\le B_*$, where $z$ includes the large-prime constants.

Take a compact exhaustion on $[\SL_2]$. Representatives may
be taken with integral finite components and real components
in a bounded set for each compact piece, by strong approximation.
For each fixed such $g_2$, the remaining ordered-pair sum,
apart from the weight and $D_c$, is a theta function on
$U\backslash G(\Adel)/G(\Q)$ evaluated at $m_c h$.
Indeed $\SL_2$ commutes with $G$, preserves the large-prime
tests, and introduces only finitely many changes to the other
finite tests. Decrease the fixed level if necessary.
The real tests belong to a compact smooth family. Multiply
the theta function by a smooth compact cutoff between zero
and one on this quotient. This gives a lower bound.
The resulting functions are smooth and supported on a common
compact set. In local charts over that set only finitely many
rational pairs occur, since the real bounds are uniform and
the denominators are bounded.

To average over $[H]$, we take a compact open subgroup of
$H(\Adel_f)\cap m_c^{-1}U m_c$ contained in the kernel of
$\xi_c$. At this level both the theta function and the
character are well defined, and we may integrate first over
the real orbits. The real integrals then push
forward to the orbit probabilities of Lemma~\ref{l:unitaryvol},
including when a finite cover occurs. The lemma gives the same
Haar integral on every component, up to a uniform $o(1)$,
by compactness of the test family. Since $\tau(H)=1$ and
$\xi_c$ has image $\F_3$, the components corresponding to
each value of $\xi_c$ have mass $1/3$. The mean of our weight
on the three parts is
\[
 \frac13\sum_{i=0}^2\big(B_*\pm\Re(z\zeta^{-i})\big)=B_* .
\]
Thus, although the conductor of $\xi_c$ varies with $c$, we need
only refine the level on the unitary group. The orthogonal
quotient to which we apply equidistribution remains fixed.

\subsection{The mean of the theta function}

On the whole orthogonal quotient the mean of the ordered-pair
sum is the product of the residue integrals for $d\mu$.
We recall the argument of \cite[\S6]{B}. The group $G$
acts transitively on independent totally isotropic ordered
pairs over $\Q$ and its completions, since the complementary
four-space is split and allows adjustment of the determinant
and spinor norm in Witt extension. For almost all $p$ this is
also true integrally for primitive pairs. Indeed the perfect
polar pairing gives integral dual vectors. Subtracting half
their Gram matrix times the original vectors makes them
isotropic and mutually orthogonal. The complements of the
two hyperbolic planes are split unimodular of rank four,
hence integrally isometric. Reflections in vectors of unit
norm on a remaining hyperbolic plane allow either determinant
and any unit spinor class. The transporter may thus be chosen
in $G(\Z_p)$ at almost all primes.

The stabilizer of the pair is a split unipotent extension
of the spin group of the complementary four-space.
The Tamagawa numbers of $G$ and this stabilizer are one.
Unfolding the rational orbit gives the assertion, as the
invariant differentials agree up to a rational constant.
This applies first to nonnegative tests. The primitive local
integrals converge absolutely in the product. For $p>L$ the
unweighted mass is
\[
       p^{-13}p(p^4-1)(p^3+1)(p^3-1)(p^2+1)=1+O(p^{-2}).
\]
Indeed, we first choose a nonzero isotropic vector in eight
variables and then a nonzero isotropic vector in its
six-dimensional orthogonal quotient. The latter vector has
$p$ lifts. All such pairs are smooth points modulo $p$.

We may now exhaust the orthogonal quotient by compact cutoffs.
The error tends uniformly to zero on compact subsets of $[\SL_2]$.
Indeed, a fixed compactly supported function majorizes all the
real tests, and at the finite places only finitely many tests occur.
The corresponding theta sums are integrable by the preceding calculation.
The uncut Haar integral is independent of $g_2$ by invariance
of $d\mu$ under $\SL_2$. Exhausting $[\SL_2]$ therefore gives
its full volume one. All comparisons were from below, taking
$N$ to infinity before increasing the compact pieces. Since
$\sum_{|c|\asymp N}D_c\ll_L N^4$ for the allowed denominators,
the uniform equidistribution and truncation errors suffice.
We have proved the lower comparison with $B_*$ times the sum
of the full products of local integrals. We will impose $v_p(d)\le1$ for $p>L$ after summing over $c$.

\subsection{Summing over the level}

It remains to sum over $c$. Before imposing $v_p(d)\le1$
at $p>L$, we may write the product of the local integrals
for a fixed $c$ as
\[
 |c|^3\,I_\infty(c/N)\prod_p I_p(c),
 \qquad I_p(c)=|c|_p^3\int\Phi_{p,c}\,d\mu_p .
\]
This uses the product formula, and $I_\infty$ is the real
residue integral. We have reassembled the subdivisions of
the finite tests. A finite sum of products is understood for the auxiliary
conditions. At $p\le L$ the functions have compact support away
from zero and are locally constant. At $p>L$ the factor is
zero off valuations zero and one. At valuation zero it is
$1+O(p^{-2})$, and at valuation one its ratio to the preceding
value is $1\mp p^{-3}$ by Lemma~\ref{l:fiber} and the spin
isometry. Thus the product is bounded for fixed $L$, proving
the asserted negligible loss from levels without a split
prime divisor.

Consequently the sum divided by $N^4$ tends to
\begin{equation}\label{e:level}
     \int_\R |t|^3 I_\infty(t)\,dt\
                        \prod_p\int_{\Q_p}I_p(c)\,dc .
\end{equation}
For a finite set of primes this is the ordinary Riemann sum
in progressions after clearing the common denominator, with
additive Haar measure giving $\Z_p$ volume one. For the tail
one uses $\sum_{p>P}p^{-2}=o(1)$ for the Euler factors and
the bound $O_L(\sum_{p>P}p^{-2}+N^{-1/2})$ for the proportion
of levels divisible by some $p^2$, $p>P$. In applying this
argument we may keep the unrestricted integrals to the end
and then impose $v_p(d)\le1$ in \eqref{e:level} by positivity.
This avoids any uniformity assertion for a new infinite list
of congruence tests.

After that restriction \eqref{e:level} is exactly the product
calculated in Section~\ref{s:measure}, with $N=1$ in the
real integral. We obtain \eqref{e:thetalower}.

\section{The sieve}\label{s:sieve}

We bound the contribution to \eqref{e:theta} from $p^2\mid d$
for some $p>L$. In this section divisibility is in $\Z_p$.
The finite tests ensure $d$ is integral at the remaining primes
as well, since $F$ has an integral model outside $T$.
We bound the weight $B_*\pm\Re\mathscr Z_c$ by $2B_*$.
All constants may depend on the prescribed family and real
weights, including $R_0$, but will be independent of $L$.

At split primes we may apply \cite[Proposition~27]{B}
directly. We first prove the corresponding estimate at inert
primes.

\subsection{The local multiplicity at an inert prime}\label{s:unitarysieve}

Suppose $p>3$ is inert in $\Q(\zeta_3)$. In this subsection
$E=\Q_p(\zeta_3)$, $O=\OO_E$, and lengths are over $O$.
Fix a pair $X,Y$ of traceless self-adjoint matrices spanning
a totally isotropic plane for $-\Tr(Z^2)/2$. Let $F=c\det(sX+wY)$ be integral with
$2e\le v_p(\disc F)\le 2e+1$, and write
$k=v_p(\operatorname{cont}F)$, $t=v_p(c)\in\{0,1\}$. Thus
$2k\le e$.

\begin{lemma}\label{l:unitarysieve}
The number of local lattices up to homothety, including the
graph data, is
\[
             \ll (1+e)^3p^{\lceil4k/3\rceil}.
\]
\end{lemma}

\begin{proof}
Write $T$ for the lattice in the underlying Hermitian space.
At level zero it is unimodular up to scaling the form, and both
matrices preserve it. At level one take a basis in which the
form, up to a scalar, has matrix $\diag(1,pJ)$ with $J$
unimodular Hermitian. Each matrix has the shape
\[
     \begin{pmatrix}a&r\\ p^{-1}v&W\end{pmatrix},\qquad
       v\equiv\theta\begin{pmatrix}0&-1\\1&0\end{pmatrix}r^t\pmod p,
\]
with integral blocks. The first row line modulo $p$ is determined
by the radical of the form modulo $p$. There are at most $p+1$
choices of $\theta$, since its norm is $-1/\det J$ modulo $p$. If either
matrix is nonintegral, $\theta$ is unique.

For $t=1$ replace $T$ by $L=pT^\#$, where duality uses the
displayed form, and divide the form by $p$. In the new basis
the matrices have blocks $a,p^{-1}r,v,W$. A matrix preserves $L$
if and only if $p\mid r$, equivalently $p\mid v$ by the graph
condition, i.e., if and only if it preserves $T$.
For $t=0$ put $L=T$.
The resulting Hermitian form $B$ on $L$ has determinant of
valuation $t$. We can use one fixed $B$ for all $L$ at this
level. Indeed scalar factors having the required determinant
parity differ by a unit times an even power of $p$, and we can
rescale the lattice. The change from $T$ to $L$ is reversible
up to homothety. For $Z=X,Y$ we have
\[
       pZL,\ pZ^2L\subset L,\qquad B(L,ZL)\subset O .
\]
At level one these inclusions follow by block multiplication
and the Gram matrix $\diag(p,J)$.

As in \cite[\S15.2]{B}, change the two variables over $\Z_p$ so
that
\[
    \det(sX+wY)=ms^3+A sw^2+D_1w^3,\qquad v_p(m)=k-t.
\]
If $k=0,t=1$, the operator $X^{-1}=X^2/m$ preserves $L$ and
satisfies the Eisenstein equation $z^3=1/m$. Thus $L$ is a
fractional ideal in a totally ramified cubic extension of $E$.
There are at most three choices up to homothety, and the
graph parameter is unique.

Otherwise put $\ell=k-t\ge0$. Let $S_0$ be the maximal order
in $\Q_p[X]$ and $S=S_0\otimes_{\Z_p} O$ that in $E[X]$.
The characteristic polynomial $z^3-m$ gives
\[
     [S_0:\Z_p[X]]=p^{\ell-\epsilon},\qquad
      \epsilon=\ind_{3\nmid\ell},
\]
by comparison of discriminants. Identify the underlying space
with the regular $E[X]$-module. Put $b=0$ if both matrices
preserve $L$ and $b=1$ otherwise. Thus $b\le t$ and $L$ is
stable under $R=O+p^b OX+p^b OX^2$, of colength
$a=\ell-\epsilon+2b$ in $S$. We use the inclusion $p^aS\subset R$.

There are $O((1+e)^2)$ possibilities for $I=SL$ up to homothety.
Indeed $p^{a+1}YI\subset I$, so the argument for the maximal
lattice in \cite[\S15.2]{B} applies over the unramified extension
$E$. To recall it, in the totally ramified case there are at most
three classes. Otherwise split the algebra over an unramified
extension and let $n_i$ denote the three coordinate valuations
of $I$. We have
$v_p(Y_{ij})+n_j-n_i\ge-a-1$. In this basis $Y$ has zero diagonal
by the trace equations and the missing $s^2w$ coefficient.
If $v_p(D_1)\le2e+2$, some directed three-cycle has product
of valuation at most $2e+2$. Otherwise the discriminant bounds
$v_p(A)$ by $2e+1$, so some $Y_{ij}Y_{ji}$ has valuation at most
$2e+1$. There must be two such unordered pairs since the three
products sum to zero. In either case the inequalities on these
edges restrict two independent differences to intervals of
length $O(1+e)$.

Fix $I$ and $j=\operatorname{length}(I/L)$. Here $j\le3a$
and the determinant condition fixes the scaling of $I$. A
proportion at least $1-3/p^2$ of the $u\in L$ satisfy $Su=I$,
by avoiding the proper residue subspaces in the at most three
field factors.

\lead{A generator determines the lattice.}
For such a $u$ we have
$B(u,I)=B(I,I)=p^{-r}O$, since $X$ is self-adjoint and $S$
is stable under adjunction. Necessarily $r\ge0$ since
$v_p(\det B|_I)=t-2j\le1$. If $r=0$ this forces $L=I$.
Otherwise choose $v\in I$ with $B(u,v)=p^{-r}$. The plane
on $u,v$ is unimodular for $p^r B$, since $B(u,u)$ is integral.
Complete to a basis $u,v,w$ of $I$ with $w$ orthogonal to this
plane. Then $v_p(B(w,w))=t-2j+2r$.
Pairing with $u$ shows that the $v$-coordinate of every element
of $L$ is divisible by $p^r$, so $j\ge r$. Its component in the plane
therefore has integral norm. Integrality of the full norm now
shows that the $w$-coordinate is divisible by $p^{j-r}$, since
$t\le1$. Comparing indices gives
\[
                L=Ou+O p^rv+O p^{j-r}w .
\]

\lead{Counting the generators.}
Write $I=u_0 S$. In these coordinates $B$ has the form
\[
      B(u_0z,u_0z')=\Tr_{E[X]/E}(\xi z\overline{z'}),
                \qquad \xi\in\Q_p[X]^\times ,
\]
taking the first argument linear. Indeed the adjoint involution
fixes $X$, so this follows from the trace pairing.
The symmetric pairing $Q(z,z')=\Tr_{\Q_p[X]/\Q_p}(\xi zz')$
on $S_0$ has determinant of valuation $t-2j$.
For $u=u_0 z$ as above, $z\in S^\times$, and
$B(u,u),B(u,Xu),B(u,p^b X^2u)$ are integral. Thus
$z\bar z$ belongs to the dual under $Q$ of
\[
              M=\Z_p+\Z_p X+p^b\Z_p X^2 .
\]
With $S_0$ of volume one, this dual has volume
$p^{t-2j+\ell-\epsilon+b}$. The norm maps $S^\times$
onto $S_0^\times$ and carries Haar probability to Haar probability,
since the quadratic algebra over each factor is split or
unramified. Consequently, with $I$ of volume one, the possible
generators have measure $O(p^{t-2j+\ell-\epsilon+b})$.
Each $L$ contributes $\gg p^{-2j}$, and the sets of generators
are disjoint by the preceding paragraph. This gives
$O(p^{k-\epsilon+b})$ lattices.

When $b=1$ the graph is determined. When $b=0,t=1$ we allow
all $p+1$ choices. The resulting exponent is at most $k+t$,
which is at most $\lceil4k/3\rceil$ in the cases under
consideration. Summing over $I$ and $j$ proves the lemma.
\end{proof}

\subsection{Summing over the conductors}

Write
\[
    d=n^2 D',\qquad D'=\disc\Q(\sqrt d),\qquad
    D=\disc\Q(\sqrt{-3d}),\qquad s=\eta n\sqrt D .
\]
All prime divisors of $n$ exceed $L$, and $n>1$ in the error.
Indeed $d$ is locally fundamental at every prime at most $L$.
Since $n$ is a unit at $3$, the ratio $\eta$ is as before.
In the real weight we now use $n^2D$ in place of $D$.

\begin{prop}\label{l:sieve}
The contribution to \eqref{e:theta} from $n>1$ is $O(N^4/L)$.
\end{prop}
\begin{proof}
We bound the weight as above and unfold the integral.
At $p\le L$ the orbital integrals are bounded by a fixed
constant for $p\in T$ and by one otherwise. For the primes $p>L$
not dividing $n$ they are at most one by
Lemma~\ref{l:fiber}. At $p^e\Vert n$ let $k_p$ be the content
exponent of an integral model of $F$, so $2k_p\le e$. For
each such integral binary class the conjugation integral,
divided by $\vol K'_p$, counts possible lattice and graph
data. The action on these data is transitive and the
stabilizer is exactly $K'_p$. By Lemma~\ref{l:unitarysieve}
and the split bound, this multiplicity is at most
\[
               C(1+e)^4 p^{\lceil4k_p/3\rceil}.
\]

We next sum over the binary models. We fix the maximal
compact subgroups $\SL_2(\Z_p)$ and, at each prime of $T$,
choose one integral-basis coset giving a bounded model for
each local rational binary orbit that occurs. Such choices
are possible by compactness and local sections. At $p\le L$ outside $T$ use the upper bound one
on the orbital integral and assign the unique coset giving
an integral model, whether or not the chosen test is supported
there. At $p>L$ decompose the substitution integral into
integral left cosets. At primes away from $n$ there is only one such
coset, by the elementary divisor argument in
Section~\ref{s:graph}. Each collection of cosets gives one
global binary form up to $\SL_2(\Z)$ by strong approximation
for $\SL_2$. Different choices for the same rational orbit
give distinct integral classes since the rational binary
stabilizer is trivial. Different rational binary orbits also give
distinct classes. Clear the bounded denominators by a fixed even
integer $q$ supported on $T$. Since
$\disc(qF)=D'(9q^2n/4)^2$, this changes neither the content nor
the conductor exponents outside $T$.

The cubic order estimate in \cite[\S15, (62)]{B} now bounds
the number of binary classes, for fixed $D,n$ and content
exponents, by
\begin{equation}\label{e:Fbound}
             \ll h_3(D')\prod_{p^e\Vert n}
                       C(1+e)^2p^{\lfloor(e-2k_p)/3\rfloor}.
\end{equation}
Here $h_3(d)=|\Cl(\Q(\sqrt d))[3]|$.
Indeed the quadratic resolvent is the field of discriminant
$D'$. The conductor of the field is bounded at the fixed
primes and otherwise divides $n$ after the square of the
content is removed. The ray class estimate costs at most a
constant per prime of $n$, and the number of local suborders
of index $p^j$ is $O((1+j)p^{\lfloor j/3\rfloor})$ by the
elementary divisor count of \cite[\S15]{B}.

For the marks the corresponding bound is
\begin{equation}\label{e:Mbound}
             \ll h_3(D)\prod_{p^e\Vert n} C(1+e)p^{\lfloor e/3\rfloor}.
\end{equation}
We give the details since the marks now belong to the quadratic
field of discriminant $D$, whereas the binary forms have
quadratic resolvent of discriminant $D'$.
In a graph lattice $cZ_1 Z_2$ is integral for any two of
its matrices. Thus $x,y$ are integral outside $T$
by the trace and commutator formulas in \eqref{e:invs}.
Consequently $\beta=(y+sc)/2$ is integral there, and
$\Nm\beta=x^3$. At the prescribed primes $c,x$ lie in fixed
compact subsets away from zero. We may clear denominators
by multiplying $\beta$ by a fixed cube supported on
$T$ and $x$ by the corresponding square.

Factor $(\beta)=\ga\mathfrak j^3$ with $\mathfrak j$ primitive
integral and $\Nm\ga=A^3$, using the entire bounded local
parts in $\ga$ at the prescribed primes. Away from $n$ and
$T$ the primitive cube condition holds by the local
tests or by the split calculation. At $p^e\Vert n$ put
$h=\min_{\mathfrak p\mid p}v_{\mathfrak p}(\beta)$,
normalizing $v_{\mathfrak p}(p)=1$. The coefficient of
$\sqrt D$ in the skew part has valuation $e+v_p(c)$ up to
a unit, so $\lfloor h\rfloor\le e+1$. At an inert or
ramified prime, put the entire local ideal in $\ga$.
At a split prime with exponents $h,h+l$ put $h,h+(l\bmod3)$
in $\ga$. In all cases $v_p(A)\ge2h/3$, and there are
$O(1+e)$ choices. If $h<e$, the congruence to a rational
integer modulo $p^e$ implies $h$ integral, with all valuations
equal to $h$ and $3\mid h$. Then $\beta/p^h$ is a rational
unit modulo $p^{e-h}$.

For fixed $\ga$ the possibilities $(\beta_0,J)$ with
$\ga J^3=(\beta_0)$, up to scaling, number $O(h_3(D))$ by
the unit theorem. Write $\beta=\beta_0 z_0^3$. The vector
$z_0$ is primitive in $J^{-1}$. At $h<e$ the rational unit
congruence selects at most three projective classes modulo
$p^{e-h}$, since the unit group modulo scalar units has
cyclic prime-to-$p$ quotient. Each class lies on a sublattice
of index $p^{e-h}$. Combining them gives at most
$3^{\omega(n)}$ lattices of index $b_0=\prod_{h<e}p^{e-h}$.
The vectors remain primitive there. In the embedding
$z_0\mapsto\beta_0^{1/3}z_0$ their lengths are $O(N)$
and the covolumes are constant
multiples of $A b_0\sqrt{|D|}$. A planar lattice of covolume
$V_0$ has $O(1+N^2/V_0)$ primitive vectors in a ball of
radius $O(N)$, by taking a reduced basis and counting only
two primitive vectors if all are collinear. Thus the count
per lattice is $O(1+n/(A b_0))$. At $h<e$ the exponent in
this ratio is at most $h/3$, and at $h\ge e$ at most
$e-2h/3$. Both are at most $e/3$. This proves
\eqref{e:Mbound} since $\beta$ determines $c,x,y$.

For each rational binary class and mark there is at most
one rational ordered orbit, as before. The total exponent
allowed at $p^e\Vert n$ is
\[
  \lceil4k_p/3\rceil+\lfloor(e-2k_p)/3\rfloor+
           \lfloor e/3\rfloor\le e\ind_{e\ge2}.
\]
Indeed the left side vanishes for $e=1$, and for $e\ge2$ it is an
integer at most $(2e+2k_p+2)/3\le e+2/3$, since $2k_p\le e$.
The quadratic second moment bound
\cite[Theorem~4]{B} gives
$\sum_{|D|\le Y}h_3(D)h_3(D')\ll Y$
by Cauchy--Schwarz, since reflection has bounded multiplicity
and $|D'|\ll |D|$. As $|D|\ll N^4/n^2$, the error is therefore
\[
 \ll N^4\left(\prod_{p>L}
       \left(1+\frac{C'}{p^2}
          +\sum_{e\ge2}\frac{C(1+e)^8}{p^e}\right)-1\right)
           \ll N^4/L .
\]
The restrictions at $p\le L$ outside $T$ were used
only for primitivity, integrality, and the upper bound one
on orbital integrals. In particular the constant is independent
of $L$ and of the auxiliary specifications.
\end{proof}

\section{Cancellation for nonnorm characters}\label{r:conclude}

Since we seek a lower bound for the weighted count of pairs,
it suffices to bound from above the total weight of the marks
on each pair. By averaging over a finite set of scales we
obtain a uniform bound even for lattices with very short
vectors.

\begin{lemma}\label{l:remove}
Average the product of \eqref{e:markreal}, with the factor $W$
omitted, and \eqref{e:markfinite} over
$R_0=2^j$, $1\le j\le J_0$, and sum over primitive marks satisfying
the finite restrictions at $T$. The result is at most
$1+o(1)$ as $J_0\to\infty$, uniformly in $d$ and $b$.
\end{lemma}
\begin{proof}
Divide the embedding lattice by $|D|^{1/4}$. Its area is
$V_0=\kappa_\infty A$, bounded above and below in our family.
Write $\lambda_1\le\lambda_2$ for its successive minima,
so $\lambda_1\lambda_2\asymp V_0$. In any integral basis,
the conditions at $T$ are congruences of bounded
modulus with relative densities $\delta_p(b)$ among primitive
vectors. This follows from the fixed bounds in their definition.
In particular these positive densities are bounded below.

For every $R_0$ the normalized weighted count is bounded by a
fixed constant by the planar estimate used in Section~\ref{s:sieve}.
For $R_0<\lambda_2/C_1$, with $C_1$ large enough for the support,
only two primitive vectors are possible, with total weight
$O(R_0^{-2})$. For $R_0>H_0\lambda_2$ impose primitivity only
at primes $p\le P_0$, including $T$. By positivity
this gives an upper bound. For fixed $P_0$ the resulting sum
before normalization is
\[
  \frac{R_0^2}{V_0}\prod_{p\le P_0}(1-p^{-2})
          \prod_{p\in T}\delta_p(b)
         +O_{P_0,\varphi}(R_0^2/H_0).
\]
Indeed the diameter of a reduced fundamental parallelogram
after scaling by the modulus and dividing by $R_0$ is
$O_{P_0}(H_0^{-1})$, so the estimate is uniform in the residue
subsets and the lattice. The normalized main term is
$\zeta(2)\prod_{p\le P_0}(1-p^{-2})$. The intermediate interval
has only $O(1+\log H_0)$ dyadic scales. First let $J_0$ tend
to infinity, then $H_0$ and then $P_0$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:cancel}]
For $R_0=2^j$ let $U_j(N)$ be the upper sum over marked
pairs following \eqref{e:theta}, divided by $N^4$, retaining
primitivity and the finite mark conditions at $T$ but dropping
all auxiliary restrictions and extra cutoffs. Thus $U_j(N)$
is independent of $L$ and $\mathcal P$. Since the weights are
nonnegative, \eqref{e:thetalower} and Proposition~\ref{l:sieve}
give, for fixed $j,L,\mathcal P$,
\[
 \liminf_{N\to\infty}U_j(N)\ge
 B_* P_aP_b D_{\rm fam}\int W(t)\,dt
      -o_{L,\mathcal P}(1)-O_j(1/L).
\]
Now let $L$ and then $\mathcal P$ increase on the right.
The lower bound so obtained holds also for the limit inferior
of the average of $U_j(N)$ over $1\le j\le J_0$, for every
fixed $J_0$. On the other hand, by Lemma~\ref{l:remove} this
average is at most
\[
 \frac{1+o_{J_0}(1)}{N^4}
 \sum_d W(d/N^4)
    \sum_{b,a}\big(B_*\pm\Re\mathcal D(b,a)\big),
\]
where the inner sum is over the independent pairs in
\eqref{r:pairs}. Taking the limit inferior in $N$ and then
letting $J_0$ grow gives the lower bound
$B_*P_aP_bD_{\rm fam}\int W(t)\,dt$ for the normalized sum
for either sign.

By Lemma~\ref{r:total} and partial summation, the constant
term alone gives precisely this limit. Since the lower bound
holds for both signs, the mean of $\Re\mathcal D$ is zero. Smooth approximation
gives the same conclusion for intervals since the total number
of pairs also controls the error near the endpoints. Finally,
the sum in \eqref{r:sum} is real, since each character occurs together
with its inverse. Dividing by six, as in Section~\ref{r:classes},
proves the theorem.
\end{proof}

\section{The different of a cubic field}\label{r:finish}

\begin{proof}[Proof of Theorem~\ref{r:different}]
First fix $f$ and the algebras $C_p$ at a finite set $T$ containing
all primes dividing $6f$. We now impose no congruence conditions on
$d$ beyond those specified by the local algebras. By
Theorem~\ref{r:cancel} with $m=1$, it suffices to show that the
average of $q_0(\OO_C)$ is one.

The trivial character contributes one. Since the norm on units is
onto outside $T$, the group on the right of \eqref{r:normmap} is
fixed. For each of its nontrivial characters $\lambda$, the
contribution is $\prod_{p\in T}\lambda_p(|\Delta|\Nm\delta_p)$,
where the local generators $\delta_p$ of the codifferent may be
fixed once the algebras are specified.
The discriminant is uniformly distributed on its unit-square
coset at each prime of $T$, independently at the different primes.
Indeed, the twisted action of $\GL_2(\Z_p)$ on binary cubic
forms preserves both the measure and the associated order,
while multiplying the discriminant by the square of the
determinant. Now apply the count with local
specifications and the sieve for fundamental discriminants outside
$T$ as in Section~\ref{s:unmark}. A nontrivial $\lambda$ is
nontrivial on the unit squares at some prime in $T$, since it
has order three. Its contribution therefore has mean zero.

This proves the assertion with $f$ and the local algebras fixed,
and hence in the families of Theorem~\ref{t:local}. Finally,
$0\le q(C)\le h_3(C)$, so \eqref{eq:ctail} and the estimate for
the two exceptional resolvents in Section~\ref{s:end} allow us
to sum over $f$. This proves the theorem for each signature.
\end{proof}

\begin{remark}
The same argument applies with any fixed index $m$ and fixed
local types of Gorenstein orders in Theorem~\ref{r:cancel}, if
one imposes no further congruences on $d$. Indeed the number
of orders in each field is the product of the fixed numbers of
embedded orders at the primes dividing $m$, and
$\disc R=m^2\Delta$. Hence the mean of $q(R)$ over these orders
is again one whenever the family has positive density.
\end{remark}

\subsection*{Acknowledgments}

This work (along with \cite{B}) represents a human--AI collaboration between the author and Claude and GPT.   The key ideas were human, but the computations were greatly aided by AI.  We also thank the National Science Foundation for its kind support (Grant DMS-2302590).

\end{document}